\documentclass[11pt,a5paper]{article}
\usepackage[margin=16mm,top=18mm,bottom=19mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks,pdfauthor={David Ganz},pdftitle={Small tangent spaces for odd-degree apolar algebras}]{hyperref}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks
\title{Small tangent spaces for\\odd-degree apolar algebras}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the Hilbert function of the quotient by the square of the apolar ideal of a general divided-power form of odd degree at least five in at least five variables, in every characteristic. This proves the corresponding cases of the Iarrobino--Kanev small tangent space conjecture. In four variables we prove the conjecture for odd degrees from fifteen through twenty-seven and for an explicit infinite tail. We give a uniform proof in the conjectured cubic range. The main construction deforms a sum of evaluations at a star configuration. First-order relations on products detect transverse derivatives. Second-order relations detect the remaining values. We also construct zero-one forms valid over every field above a polynomial dimension threshold.
\end{abstract}
{\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{1.8em}}
\makeatother
\tableofcontents
}
\section[Introduction]{Introduction}
A homogeneous equation of degree $d$ can encode a finite scheme by specifying the linear relations among all its contractions. Varying the equation varies the scheme, and translating the scheme gives another family of variations. When do these two operations already account for every embedded first-order deformation? Even when the equation is general, a dimension count alone does not answer this. The difficulty is that the relations come from one functional. They are far from independent random polynomials.

We work over an algebraically closed field $k$ of arbitrary characteristic. Put $S=\operatorname{Sym} U$ with $\dim U=n$, and put
\[
b_j=\dim S_j=\binom{n+j-1}{j}\qquad (j\ge0).
\]
A divided-power form $F\in S_d^*$ assigns a coefficient to each degree-$d$ monomial. For $i\le d$ the degree-$i$ part of its apolar ideal $I=I_F$ consists of those $f\in S_i$ such that $F(fg)=0$ for all $g\in S_{d-i}$. The entire component $S_i$ lies in $I$ for $i>d$. The apolar algebra is $A=S/I$. Throughout, \emph{general} means on a nonempty Zariski open subset of the specified affine space. All powers of ideals in the statements below are ordinary powers.

\begin{theorem}\label{main}
Let $d=2s-1$. In each of the following ranges a general $F$ is compressed, meaning that $\dim A_j=\min(b_j,b_{d-j})$ for $0\le j\le d$, and satisfies the small tangent space condition
\[
\dim(S/I^2)_j=\begin{cases}
 b_j&0\le j\le d,\\
 n&j=d+1,\\
 0&j>d+1 .
 \end{cases}
\]
The ranges are
\begin{enumerate}
\item $n\ge5$ and $d\ge5$ odd,
\item $n=4$ and either $8\le s\le14$ or $s+2\ge10^{10}$,
\item $d=3$ and either $n=6$ or $n\ge8$.
\end{enumerate}
In each case the products of elements of $I_s$ already span $(I^2)_{2s}$ and their linear multiples span $S_{2s+1}$.
\end{theorem}

The last assertion in degree $2s+1$ is slightly more precise than the Hilbert function. A priori $I_sI_{s+1}$ could be larger than $S_1(I_s)^2$. For the proof it is useful to keep the stronger assertion separate, especially when a rank test in one degree is made at a different form from the rank test in the next.

\begin{corollary}\label{component}
Let $h=2\binom{n+s-1}{n}$ and $B=\binom{n+d}{n}$. In the ranges of Theorem~\ref{main}, the point defined by a general $F$ in the Hilbert scheme of $h$ points in $\mathbb A^n$ is smooth of dimension
\[
B-h+n .
\]
It lies on a unique irreducible component. This component is elementary, meaning that its closed points have one-point support. It is the closure of the family given by translation and variation of an inverse system of degree at most $d$ with compressed top form.
\end{corollary}

We give the proof in Section 2. The closure description permits nonhomogeneous equations. For example, in five variables and degree five, the graded algebra has Hilbert function $(1,5,15,15,5,1)$ and length $42$. The dimension is $252-42+5=215$. Varying only the top form and the support gives at most $125+5=130$ parameters. The gap of $85$ is geometrically essential.

\subsection{Which cases of the conjecture are covered?}

The small tangent space method goes back to Emsalem and Iarrobino \cite{EI}. The theory of compressed algebras \cite{Iar} gives the extremal Hilbert functions for the quotient by $I$. Iarrobino and Kanev \cite[Conjecture 6.30]{IK} ask for a further extremal property of the quotient by its square. We use the precise three ranges in Szafarczyk \cite[Conjecture 3]{Sz}. Theorem~\ref{main} covers the five-variable and higher-dimensional ranges there, respecting the prescribed exception to the cubic statement. We make no positive assertion for the exceptional pair $(7,3)$. In four variables the conjecture begins at $d=15$. Our finite calculation covers the first seven odd degrees starting there. A separate proof covers an infinite tail, leaving the finite interval $15\le s<10^{10}-2$.

The distinction matters in giving credit for earlier cases. Iarrobino and Macias Marques \cite[Question 2.20 and note 22]{IM} record computer calculations reported in \cite{IK} for the compressed functions in four variables of degree fifteen and five variables of degree five, as well as early cubic calculations. Our five-variable proof treats all odd degrees from five on and controls every residue characteristic. It does not rely on those finite computations. The four-variable proof in Sections 8.5--8.6 uses exact integer determinants and includes the previously studied endpoint in its all-characteristic range. Its calculations are independent of the proof for large degree.

Szafarczyk \cite[Theorems 2 and 3.1, Section 4]{Sz} proves the cubic conjecture in characteristic zero, gives an all-characteristic proof for $n\ge18$, and reports computations for smaller dimensions in characteristics zero, two and three. The contribution of Section 9 is a different proof by increasing the dimension by two. It also treats the remaining small dimensions uniformly in characteristic. The geometry of the small cubic cases has a substantial separate literature. See Casnati and Notari \cite{CN} for degree ten, Casnati, Jelisiejew and Notari \cite{CJN} for ray families, Jelisiejew \cite{VSP} on degree fourteen and Bertone, Cioffi and Roggero \cite{BCR} for smoothable Gorenstein examples. Here degree of a finite scheme means its length, distinct from the degree of its dual generator.

The geometric inference from tangent spaces belongs to the theory of elementary components, in particular Jelisiejew \cite[Theorem 4.5]{J}. We give a dimension argument specialized to compressed odd socle degree, in part because it makes the parameters and their redundancies explicit. The decomposition problems for arbitrary local Gorenstein algebras in \cite{Iar94,IM} are broader. Our components have a dense family with symmetric Hilbert function. This does not settle the question in \cite[Question 2.20]{IM} about generic examples with nonsymmetric Hilbert function.

\subsection{How the deformation works}

Consider first $n\ge6$ and $s\ge3$. The middle kernel $K=I_s$ has dimension $b_s-b_{s-1}$. Its square means the image of the map
\[
\operatorname{Sym}^2 K\longrightarrow S_{2s}.
\]
We want a cokernel of dimension exactly $n$. We start at a form for which this cokernel is much too large but can be completely described.

Take $m=n+s-2$ hyperplanes in linear general position in $\mathbb P(U^*)$. Their intersections in groups of $n-1$ give $b_{s-1}$ points. This is a star configuration in the sense of \cite{GHM}. Its squarefree product generators suit the map above. The initial form is a sum of evaluations at the points. The dual cokernel is the space of values and transverse first derivatives at all of them. The distinction between ordinary and symbolic squares is potentially important here, since double vanishing is a local condition. We prove the needed equality of spaces in degree $2s$ by an explicit bounded-exponent argument. For the broader study of symbolic powers of star configurations see \cite{Man}.

Now add a general form multiplied by a parameter $z$. Two splittings of the same product of hyperplanes define a relation at $z=0$. Their difference after lifting has zero constant term. The coefficient of $z$ tests derivative coordinates of a putative persisting functional. It cannot test values, since every term still has a factor vanishing on the original points. After removing translations, the coefficient of $z^2$ tests values, but a new derivative vector appears in that equation. Consequently injectivity of the quadratic test by itself would not suffice. The central step in Section 3 proves injectivity after quotienting by the image of the linear test.

Two small incidence structures separate these tests. Complements of lines in the Fano plane isolate a single value, and stars of vertices of a tetrahedron equate derivative coordinates. The Fano plane serves as an abstract incidence system over every field. We do not represent its incidence matroid by vectors over the ground field. Dependencies among the original hyperplanes are used only after these local tests, to turn constants indexed by hyperplanes into a single translation.

For $n=5$ one loses a label in each incidence argument. Sections 4 and 5 replace both designs by local rank calculations on eight or seven labels. For $s=3$ there are only six labels. Sections 6 and 7 use a cyclic grading directly on quintics, with a separate first-order obstruction in characteristic two. Section 7 also gives a short independent arithmetic certificate for the entire quintic case. For $n=4$ both tests are coupled on every four-set. Instead of separating them by support size we arrange sparse marks that isolate a value without triggering a derivative. Section 8 quantifies the resulting probability estimates and then returns to cyclic gradings for the small degrees.

Two further constructions address different aspects of the question. Section 9 uses a two-dimensional summand carrying all symmetric bilinear forms to pass between cubic cases. Section 10 gives a stronger arithmetic conclusion in a more restricted range of dimensions. There, one fixed zero-one coefficient vector works over \emph{every} field. Finally we quantify the passage to finite fields in the other ranges and explain one application of the cubic examples to tensor decompositions.

\section[The tangent criterion]{The tangent criterion}

\subsection{Contraction and duality}

Extend $F$ by zero on all other degrees. The linear functional induced on $A$ gives a perfect pairing $(a,b)\mapsto F(ab)$. Indeed the radical on $S$ is exactly $I$. For every nonzero class in $A_i$ some class in $A_{d-i}$ pairs nontrivially with it. This is the inverse-system description of a graded Artinian Gorenstein algebra. It avoids all normalizations by factorials. For instance the functional assigning one to $x^p$ and zero to other monomials of degree $p$ remains nonzero in characteristic $p$, even though the ordinary derivative of $x^p$ vanishes.

Write $C_i(F):S_i\to S_{d-i}^*$ for the pairing map. If $C_s(F)$ is onto, its transpose is injective. Then $C_j(F)$ is injective for each $j<s-1$, since a nonzero element of its kernel could be multiplied up to degree $s-1$ in the polynomial ring. Transposing again gives compression. Summing the dimensions in the first half and using symmetry gives
\[
\dim A=2\sum_{i=0}^{s-1} b_i=2\binom{n+s-1}{n}.
\]
Thus $I^2$ starts in degree $2s$, with first piece $K^2$ for $K=\ker C_s(F)$. In particular $I/I^2$ coincides with $S/I^2$ in every degree above $d$.

Let $T$ denote the tangent space to the Hilbert scheme at $[I]$. A first-order flat deformation over $k[\epsilon]/(\epsilon^2)$ gives an $S$-linear map $I\to A$ by lifting $f$ to $f-\epsilon g$ and recording the class of $g$. Flatness ensures independence of the lift, since an element killed by $\epsilon$ in a flat module is divisible by $\epsilon$. Conversely, given a map $\psi$, take all $f-\epsilon g$ with $f\in I$ and $g\bmod I=\psi(f)$. These form an ideal by linearity over $S$. A basis of $A$ lifted to $S$ freely generates the deformed quotient over the dual numbers, by reducing first the constant term and then the coefficient of $\epsilon$. This proves the tangent identification.

All these maps factor through the conormal module $I/I^2$. Composing with $F$ identifies
\[
T=\operatorname{Hom}_A(I/I^2,A)\simeq (I/I^2)^*.
\]
For the inverse, send $f$ to the unique element $a_f$ satisfying $F(ba_f)=\ell(bf)$ for all $b\in A$, given a functional $\ell$ on the conormal module. Perfectness implies $A$-linearity. With a degree-$q$ map defined to shift the degree by $q$, this gives
\[
T_q \simeq ((I/I^2)_{d-q})^* .
\]
In particular the desired Hilbert function means that $T_{-1}$ has dimension $n$ and $T_q=0$ for $q<-1$.

An infinitesimal translation differentiates $f$ by a derivation $\partial_\xi$ with constant values on $U$, for $\xi\in U^*$. Its functional on $S_{d+1}$ is $D_\xi F:f\mapsto F(\partial_\xi f)$. The product rule shows directly why this annihilates $K^2$. We check independence in our constructions. The dimension of a space of formal directions alone would not suffice in positive characteristic, where orbit maps can be inseparable.

\subsection{The parameter count with lower terms}

\begin{proposition}\label{family}
Let $F$ be homogeneous and compressed of degree $2s-1$. If it has the square quotient of Theorem~\ref{main}, then the conclusions of Corollary~\ref{component} hold at $[I_F]$.
\end{proposition}

\begin{proof}
Let $R=S/(U)^{d+1}$ and let $\mathcal V\subset R^*$ be the open set of all functionals $f$ whose homogeneous top part is compressed. Its dimension is $B$. For $f\in\mathcal V$ take the radical of its multiplication pairing. This gives an ideal by associativity. To compute the rank, put
\[
L=\bigoplus_{i<s} S_i,\qquad H=\bigoplus_{s\le i\le d}S_i
\]
inside $R$. The $H,H$ block is zero. The $L,H$ block has full row rank. Indeed for a nonzero $u\in L$ of least nonzero degree $i$, multiplication by a suitable element of degree $d-i$ sees exactly its lowest term against the compressed top form. Consequently the full matrix has rank $2\dim L=h$. Its radical lies inside $H$ and is the kernel of the pairing against $L$ there.

Minors of fixed nonzero size give local bases for the radical and quotient, hence a finite flat family. Pull back the ideals to $S$ and translate them by arbitrary vectors of $\mathbb A^n$. This defines a morphism from an irreducible variety of dimension $B+n$ to the Hilbert scheme. On geometric points the support recovers the translation uniquely, since the algebra before translation is a quotient of $R$. Once the translation is removed and the ideal fixed, any functional in that fiber factors through the $h$-dimensional quotient. Conversely the functionals on that quotient with nondegenerate multiplication pairing and compressed top part form a nonempty open subset of its dual. Thus each nonempty geometric fiber has dimension $h$.

The closure of the image has dimension $B+n-h$ by the fiber dimension theorem. At the given point the tangent dimension is
\[
\dim I/I^2=\dim S/I^2-\dim S/I=B+n-h .
\]
Local dimension is at least the dimension of the image closure and at most tangent dimension. Equality makes the local ring regular, hence smooth over the algebraically closed field. There is a single component through the point and it equals the image closure by dimension and irreducibility.

For completeness, one-point support is closed in this setting. In the universal finite family, subtract the two evaluations of each coordinate on the fiber product of the family with itself over the base. On any closed fiber of length $h^2$, an element vanishes on all its points precisely if its $h^2$-th power vanishes in the algebra. Vanishing of each such power is closed because the algebra of the fiber product is locally free. This proves the assertion on the closure. Since $h>1$, the component has no reduced member. The point cannot also lie on the closure of the reduced locus by uniqueness of its component and openness of reducedness.
\end{proof}

\subsection{All lower terms over the good top locus}

There is a useful strengthening of Proposition~\ref{family}. Varying lower terms over a \emph{fixed} good homogeneous form never introduces a singular point of the Hilbert scheme.

\begin{corollary}
Let $F$ satisfy the hypotheses of Proposition~\ref{family}. Choose arbitrary functionals $f_j\in S_j^*$ for $0\le j<d$, put $f=F+\sum_{j<d}f_j$, and let $I_f$ be the radical of the multiplication pairing extended by zero above degree $d$. Then $[I_f]$ is smooth on the same elementary component. The associated graded algebra of $S/I_f$ for the maximal ideal filtration is $S/I_F$.
\end{corollary}

\begin{proof}
Consider the linearly weighted curve
\[
 f(t)=F+\sum_{j<d}t^{d-j} f_j .
\]
It lies in the open family used above, hence its apolar quotients give a flat family including $t=0$. For $t\ne0$, evaluating a polynomial after rescaling every variable by $t^{-1}$ and multiplying the resulting functional by $t^d$ gives exactly $f(t)$. Thus the nonzero fibers differ only by ambient automorphisms. Smoothness at $t=0$ is open, so some nonzero fiber is smooth, and therefore all are. The component membership follows from the family description.

If $g$ belongs to $I_f$ and its lowest nonzero homogeneous part is $g_i$ with $i\le d$, then testing against $S_{d-i}$ shows $F(g_i S_{d-i})=0$. Thus the ideal of lowest homogeneous parts lies in $I_F$. The quotient by the former is the associated graded algebra, which has the same length $h$ as $S/I_F$ by the constant rank argument. The containment is equality.
\end{proof}

In particular the lower-degree coefficient space above a single good $F$ maps entirely to the smooth locus, even if some of the lower terms can be removed by changes of variables. For fixed support and fixed top form the image has dimension $B-b_d-h+1$. Indeed each fiber is open in the affine space of functionals descending to the quotient and agreeing with $F$ on the image of $S_d$. This image is one-dimensional, since $(U)^{d+1}$ vanishes and the associated graded algebra has final dimension one. The fiber thus has dimension $h-1$. This recovers the $85$ lower-term parameters in the five-variable quintic example directly, without subtracting tangent weights.

\subsection{A rank test and its range of use}

The following bookkeeping will be used repeatedly. A full-rank minor of $C_s$ provides a basis of $K$ varying regularly after inverting that minor. In that basis the product matrix, and also the matrix of all its multiples by variables, have regular entries. Rank lower bounds for those matrices are open on the chart. Independence of the $D_\xi F$ is tested by a third matrix, linear in $F$. If the first rank reaches $b_{2s}-n$, the second reaches $b_{2s+1}$ and the third reaches $n$, then the theorem follows. It suffices to attain the three lower bounds at different points of the compressed locus, since this is an open subset of an affine space and is irreducible.

A useful preliminary necessary count for this test is
\[
\binom{b_s-b_{s-1}+1}{2}\ge b_{2s}-n.
\]
For five variables and quintics, the left side is $210$ and the right side $205$. The margin of five explains why accidentally retaining one extra class in every cyclic weight is serious. For four variables and $s=8$ the two numbers are $1035$ and $965$. At $s=7$ they are $666$ and $676$. Thus the proposed four-variable starting point is the first of these two cases where the elementary product count permits the conclusion.

One can also decouple the last degree from the product calculation. Once the annihilator in degree $2s$ is the translation space, a functional on degree $2s+1$ vanishing on $UK^2$ yields by contraction a linear map from $U$ to the translation parameters. Interchanging two contractions gives a system depending only on $F$. It is enough to find a single $F$ for which this system is injective, even if its product matrix has low rank. Section 3.5 exploits precisely this separation.

\section[Star configurations and finite designs]{The odd-degree small tangent space condition from hyperplane sections and two finite designs}

\textbf{Theorem.} Let $n\ge6$ and $d=2s-1\ge5$. Over any algebraically closed field, for a general divided-power form $F$ of degree $d$ in $n$ variables, the apolar algebra is compressed and its defining ideal $I_F$ in $S$ satisfies
\[
\dim(S/I_F^2)_j=
 \begin{cases}
 \binom{n+j-1}{j},&0\le j\le d,\\
 n,&j=d+1,\\
 0,&j\ge d+2.
 \end{cases}
\]
This is the range $n\ge6$, $d\ge5$ odd of the Iarrobino--Kanev small tangent space conjecture, as formulated in Szafarczyk \cite{Sz}. The result concerns a nonempty Zariski open locus. No rationality assertion over a finite field is needed.

We start with a sum of evaluations on a star configuration of points. The annihilator of the square of the initial middle kernel has independent value and first derivative data at each point. A perturbation must eliminate both types of data. Relations between products with the same multiset of hyperplane factors give the first-order equations for derivatives and the second-order equations for values. A six-vertex configuration of triples and a seven-vertex configuration of quadruples separate those equations. Relations among the hyperplanes then leave exactly the translations.

\subsection{Notation and the initial point}

Let $U$ be an $n$-dimensional vector space, $S=\operatorname{Sym}U$, and take $F\in S_d^*$. Write $I_F$ for the ideal of operators annihilating $F$ by contraction and
\[
K_F=\{A\in S_s:F(AB)=0\text{ for all }B\in S_{s-1}\}.
\]
For $\xi\in U^*$ let $\partial_\xi$ be the derivation of $S$ sending $u\in U$ to $\xi(u)$, and write $D_\xi F(q)=F(\partial_\xi q)$ on $S_{2s}$. By the product rule $D_\xi F$ annihilates the span $K_F^2$ of products of two elements of $K_F$.

Put $m=n+s-2$. Choose forms $l_1,\ldots,l_m\in U$ such that every $n$ of them are independent. Write $l_A=\prod_{i\in A}l_i$ for subsets or multisets of $[m]$, and denote multiset sum by $+$. For each $(s-1)$-subset $D$ choose a nonzero $p_D\in U^*$ annihilating the $n-1$ forms outside $D$. All its evaluations on the forms in $D$ are nonzero. Scale it so that $l_D(p_D)=1$. The polynomials $l_D$ are an interpolation basis of $S_{s-1}$ since they evaluate as the identity and number
\[
N=\binom{m}{s-1}=\dim S_{s-1}.
\]
In degree $d$ take $F_0=\sum_D\operatorname{ev}_{p_D}$. The contraction $S_s\to S_{s-1}^*$ is surjective, as the evaluations in degree $s$ are still independent by multiplying each interpolating polynomial by a suitable linear form. Its kernel $K_0$ has basis $l_A$ over the $s$-subsets $A$. They vanish at the points, and they are independent by evaluating at the common zero space of the $n-2$ forms outside each $A$, at a point where the other forms are nonzero. Their number is $\dim S_s-N$.

\subsection{Values and first derivatives suffice initially}

We prove that a functional on $S_{2s}$ annihilating $K_0^2$ is a sum of evaluations and first derivatives at the $p_D$. At each point take the evaluation and $n-1$ derivatives in directions modulo the line of $p_D$, choosing fixed representatives. They annihilate $K_0^2$. They are independent even in degree $2s-1$. Indeed $l_D^2$ vanishes to order at least two at every other point, and multiplication of $l_D^2$ by a linear form gives arbitrary values and transverse first derivatives at $p_D$. The linear form first prescribes its value, then its derivatives on a complement to the line. In degree $2s$ multiply again by a linear form of value one at $p_D$.

For the converse, the span of products of degree $2s$ in the $m$ forms with every exponent at most two equals $K_0^2$. Doubled factors go in both halves and the remaining factors split equally. We bound the codimensions of these bounded-exponent spans in degrees $2s$, $2s-1$, $2s-2$ respectively by
\[
nN,\qquad N,\qquad 0.
 \tag{3.1}
\]
The last assertion follows by expanding any occurrence of a factor of exponent at least three into a basis of $n$ forms of exponent below two. At most $s-2$ factors are saturated if one has exponent at least three. Each expansion decreases total excess over two.

Induct on $n+s$ for the other assertions. For $n=1$ there is just one monomial in each degree. For $s=1$ there are $n-1$ independent forms and the claims follow by direct counting. Otherwise filter degree $a$ by divisibility by $l_m$ and $l_m^2$. The first two successive quotients receive the bounded-exponent spans on the hyperplane $l_m=0$ in degrees $a,a-1$ using the remaining forms, with parameters $(n-1,s)$. The subspace divisible by $l_m^2$ receives the span in degree $a-2$ using those forms with parameters $(n,s-1)$. These are lower bounds for the ranks in the three pieces of the filtration. Both configurations retain linear general position. Writing $N'=\binom{m-1}{s-1}$ and $N''=\binom{m-1}{s-2}$, the bounds for $a=2s$ add to $(n-1)N'+N'+nN''=nN$. Those for $a=2s-1$ add to $N'+0+N''=N$. This proves (3.1) and the description of the annihilator.

If $B$ lies in this annihilator write its data as
\[
B(q)=\sum_D \big(r_D q(p_D)+(\partial_{\xi_D}q)(p_D)\big).
\]
The transverse derivative coordinates can be recorded as $c_{D,i}=\xi_D(l_i)$ for $i\notin D$. They are independent coordinates modulo the line of $p_D$, since the forms outside $D$ are a basis of its vanishing hyperplane. The radial derivative is a multiple of evaluation by homogeneity, also when the degree vanishes in the field. For a constant translation $D_\xi F_0$ the derivative coordinates are $c_{D,i}=\xi(l_i)$.

\subsection{The two maps on product relations}

Perturb to $F_z=F_0+zG$ for $G\in S_d^*$, using a formal variable $z$. The full rank at zero allows a basis
\[
q_A(z)=l_A-z R_A+O(z^2),\qquad |A|=s
\]
of the kernel over the power series ring, by solving with a unit maximal minor. Testing the coefficient of $z$ against $l_D$ gives
\[
R_A(p_D)=G(l_A l_D).
 \tag{3.2}
\]
For any relation $\sum_{A,B}\lambda_{AB}l_A l_B=0$, take the same combination of $q_A(z)q_B(z)$. Its constant term vanishes. Its linear coefficient is minus the corresponding combination of $R_A l_B+l_A R_B$. Each of these products vanishes at every $p_D$.

For the moment use only \textbf{multiset relations}, differences between two splittings $A+B=A'+B'$ with all four sets of size $s$. For $\alpha=A+B$ define
\[
\begin{aligned}
 M_{A,B}(c)&=
 \sum_{i\in A} c_{A\setminus\{i\},i}\,G(l_{\alpha-i})
 +\sum_{i\in B}c_{B\setminus\{i\},i}\,G(l_{\alpha-i}),\\
 N_{A,B}(r)&=\sum_{|D|=s-1}r_D\,G(l_A l_D)G(l_B l_D).
 \end{aligned}
\]
Here $\alpha-i$ removes one occurrence. Write $M(c)$ and $N(r)$ for the vectors of differences between splittings. By (3.2), the evaluation of $R_A l_B+l_A R_B$ against the derivative data $c$ is $M_{A,B}(c)$. Indeed a nonzero derivative of $l_A$ at $p_D$ requires $D=A\setminus\{i\}$ and the product of the other factors there equals one. The value data $r$ applied to $R_A R_B$ give $N_{A,B}(r)$.

\textbf{Rank lemma.} For general $G$, the solutions to
\[
M(c)=N(r)
 \tag{3.3}
\]
are exactly $r=0$ and $c_{D,i}=c_i$ independent of $D$.

One inclusion is immediate since the expression for $M_{A,B}$ then counts each occurrence of $i$ in $\alpha$ with the same coefficient. The other inclusion is a maximal rank assertion. We prove it on a linear subspace of choices of $G$.

For each $(s+1)$-subset $H$ of $[m]$ choose a point $p_H$ annihilating precisely the forms outside $H$ among the listed forms. This is possible by general position. Let
\[
G=\sum_H g_H\operatorname{ev}_{p_H}
\]
with independent parameters $g_H$. A monomial product supported on more than $s+1$ distinct forms evaluates to zero. On support of size exactly $s+1$ its value is a nonzero scalar times the corresponding parameter. We use finitely many nonempty open conditions on these parameters. They hold simultaneously because the parameter space is irreducible.

\subsubsection{Values from seven labels}

Fix $I$ of size $s-3$. There are $n+1\ge7$ indices outside $I$. Choose seven of them. For any six distinct indices there and any split into triples $X,Y$, put $A=I\cup X$, $B=I\cup Y$. The support of $\alpha$ has size $s+3$, so $M_{A,B}=0$. For a term of $N_{A,B}$ to survive, $D$ must meet $A$ and $B$ in at least $s-2$ elements each. The sum of these two intersection sizes is at most $|D|+|I|=2s-4$. Equality forces
\[
D=I\cup\{x,y\},\qquad x\in X,\quad y\in Y.
\]
Each such term is $r_D$ times a nonzero fixed scalar times
\[
g_{I\cup X\cup\{y\}}\ g_{I\cup Y\cup\{x\}}.
\]
Thus (3.3) requires the sum to be independent of the splitting of the six indices.

To prove full rank on the 21 values $r_{I\cup\{x,y\}}$, identify the seven indices with the nonzero vectors of $\mathbb F_2^3$. A line is a triple $\{u,v,u+v\}$ for distinct indices $u,v$. Set $g_{I\cup C}=1$ when the four-set $C$ is the complement of a line in the seven indices, and zero for the other four-sets there. This uses only the incidence structure, independently of the characteristic of the coefficient field.

For a six-set missing $a$, the lines through $a$ partition the other six indices into three pairs. The active four-sets in that six-set are precisely the unions of two pairs. Taking one index from each pair in $X$ gives zero, as $X$ is in no active four-set. Now take one whole pair in $X$, one in $Y$, and split the third pair $\{x,y\}$ between them. There is exactly one contribution, namely the term for this split pair. It must be zero. Every pair occurs in this way by taking the missing index to be the sum of its elements. This proves the required local rank. Intersecting the corresponding open conditions over $I$ and seven-sets forces all $r_D=0$.

\subsubsection{Derivatives from six labels}

Fix $I$ of size $s-2$ and choose six of the $n$ indices outside $I$. Use splittings of $\alpha=2I+U'$ where $U'$ is any four of these six and each factor consists of $I$ and a pair. Now $M_{A,B}$ has no contributions from $i\in I$ because the support after removing one occurrence is still of size $s+2$. For $i\in U'$ the term is a nonzero fixed scalar times
\[
g_{I\cup(U'\setminus\{i\})}\,c_{I\cup\{j\},i},
\]
where $j$ is the mate of $i$ in the chosen pairing. The scalar is independent of that pairing.

Label the six indices by the six edges of a tetrahedron. For triples $T$ in these six, give $g_{I\cup T}$ value one for the four stars at the vertices and zero otherwise. Two stars meet in exactly one edge, so a four-set contains at most one star. If $i$ is outside a star $T$, take $U'=T\cup\{i\}$. Only the term indexed by $i$ contributes. Varying the pairing forces $c_{I\cup\{j\},i}$ to be constant for $j\in T$. For a fixed edge $i$, the two stars omitting it meet and cover the five remaining edges. Thus the coordinate is independent of $j$ throughout the six-set.

This is maximal rank for these equations with $r=0$, since row constants always solve them. Again intersect the nonempty open conditions. For fixed $i$, any two $(s-1)$-subsets avoiding $i$ and differing by one exchange now give the same $c_{D,i}$. Such exchanges connect all the subsets avoiding $i$. This proves the rank lemma on the special parameter space, hence on a nonempty open set of the full space of $G$ by minors. $\square$

\subsection{The deformation argument}

Take $G$ in the full open set of the rank lemma, with the additional generic conditions specified below. Suppose $B(z)=B_0+zB_1+\cdots$ annihilates the products $q_A(z)q_B(z)$. At order zero $B_0$ has the description of Section 3.2. At order one on the multiset relations we obtain $M(c)=0$ for its derivative coordinates. By the rank lemma they depend only on the index $i$. These $m$ constants need to come from one linear functional on $U$.

Take any subset $J$ of $n+1$ indices and a linear relation $\sum_{i\in J}\lambda_i l_i=0$. There are $s-3$ indices outside $J$. Form $\beta$ by doubling all those indices and adjoining any five distinct indices of $J$. Its length is $2s-1$. For each $i\in J$, $\beta+i$ has all multiplicities at most two and splits into two $s$-subsets. Choose one splitting for each $i$. The products with coefficients $\lambda_i$ give a relation by multiplication with $l_\beta$. At order one, using the form of $M_{A,B}$ before taking differences, we obtain
\[
0=\sum_{i\in J}\lambda_i
 \left(c_i G(l_\beta)+\sum_{j\in\beta}c_j G(l_{\beta-j}l_i)\right)
 =G(l_\beta)\sum_{i\in J}\lambda_i c_i ,
\]
where the inner sum counts occurrences. The other terms cancel by the linear relation. Require $G(l_\beta)\ne0$ for each of these finitely many choices. These are nonempty open conditions on the \textbf{full} parameter space since the indicated products are nonzero polynomials. We no longer impose the sparse support used to prove the rank lemma. As every $n$ forms constitute a basis, the relations on $n+1$ forms span all linear dependencies. Hence $c_i=\xi(l_i)$ for some $\xi\in U^*$.

Subtract $D_\xi F_z$ from $B(z)$. Its constant term is now purely a combination of evaluations with coefficients $r_D$. For each individual product, its first-order correction vanishes at every $p_D$, so the new $B_1$ annihilates $K_0^2$. Let its derivative data be $c'$. At order two on each multiset relation the term involving $B_2$ vanishes by the original relation. The term from $B_1$ is $-M(c')$. For $B_0$, the unknown second-order corrections of individual factors multiply factors vanishing at all the points. Only $R_A R_B$ contributes, giving $N(r)$. We have exactly (3.3). The rank lemma forces $r=0$.

It follows that every integral series solution reduces modulo $z$ to a translation. The translations at zero are independent since their derivative data recover $\xi(l_i)$ for every $i$. If the solution space over the Laurent series field had larger dimension, one could impose $n$ constant linear normalization equations which are independent on the translations at zero, retain a nonzero solution and multiply it by a power of $z$ to obtain a nonzero reduction. That reduction would be a translation satisfying the normalizations, impossible. Thus the annihilator over the Laurent series field consists exactly of the translations. The kernel basis can be chosen by solving with a maximal minor, so this rank conclusion is a nonvanishing minor on the full-rank chart of the original parameter space. It holds for general $F$.

\subsection{Vanishing in the next degree}

It remains to rule out a prolongation of the translations. For a linear map $a:U\to U^*$ consider the equations
\[
(D_{a(u)}F)(v q)=(D_{a(v)}F)(u q)
 \quad(u,v\in U,\ q\in S_{2s-1}).
 \tag{3.4}
\]
They have only the zero solution for $F=F_0$. Indeed expand by the product rule and use independence of values and transverse derivatives at the points in degree $2s-1$ from Section 3.2. For each $p_D$ the derivative direction
\[
p_D(v)a(u)-p_D(u)a(v)
\]
must be a multiple of $p_D$. Thus $a$ maps $\ker p_D$ into the line spanned by $p_D$. The points include a basis of $U^*$ by taking the complements of all but one of the first $n$ forms, that is, taking $[m]\setminus D$ to be any $n-1$ of the first $n$ indices. On every dual basis vector in $U$ the image must therefore lie on $n-1$ independent lines, hence is zero. Injectivity of the system (3.4) is open in $F$.

Take $F$ in the intersection of these nonempty open conditions. A functional on $S_{2s+1}$ annihilating $U K_F^2$ has each first contraction of the form $D_{a(u)}F$ with $a$ linear by independence. Symmetry gives (3.4), so all contractions vanish. Hence $U K_F^2=S_{2s+1}$ and higher degrees vanish too. Surjectivity of the middle contraction gives compression by transposition and multiplication, so $I_F$ has no terms below $s$ and $(I_F^2)_{2s}=K_F^2$. This proves the asserted Hilbert function. $\square$

\section[Five variables from degree nine]{Five variables and odd degrees at least nine}

\textbf{Theorem.} In dimension $n=5$ the small tangent space conclusion of the star configuration argument holds for all odd degrees $2s-1\ge9$ in all characteristics.

The proof keeps Sections 3.1--3.2 and 3.4--3.5 of that argument and supplies the rank lemma of Section 3.3. Recall that $m=s+3\ge8$. We use complements in $[m]$, writing $\bar Z$ for a complement. Write
\[
R_U=r_{\bar U}\quad (|U|=4),\qquad C_{i,T}=c_{\overline{T\cup\{i\}},i}
 \quad(|T|=3,\ i\notin T).
\]
Thus the target is $R_U=0$ and $C_{i,T}$ constant in $T$ for each $i$.

\subsection{Local equations}

Allow perturbations $G$ which are sums, over pairs $E$ of indices, of functionals supported on the three-dimensional space where $l_i=0$ for $i\in E$. Concretely they are linear combinations of evaluations on these spaces. Every product with more than $s+1=m-2$ different indices has zero value. For support exactly $\bar E$ write
\[
G(l_{\bar E} f)=h_E(f).
\]
The $h_E$ can be arbitrary independent functionals in degree $s-2$ on the corresponding three-dimensional spaces. Indeed multiplication by the nonzero restriction of $l_{\bar E}$ is injective, so its dual is surjective, and over an infinite field evaluations span the dual. The restrictions of any three forms outside $E$ are independent.

We work on eight indices at a time. Absorb the product of the $m-8$ outside forms into every $h_E$ for a pair inside the eight. Again this leaves arbitrary independent functionals, now on cubics. For $i,j$ distinct within the eight and a triple $D$ disjoint from them, write
\[
h_{ij}(D)=h_{\{i,j\}}(l_D)
\]
in this reduced notation. Below, set differences and complements in the arguments of these functionals always use the selected eight indices.

There are two systems of equations. The first, obtained from two triples outside a common $(s-3)$-set exactly as in Section 3.3.1 of the star argument, has no derivative terms. For each six-set $Q$, with complementary pair $I$, the sum
\[
\sum_{x\in X,\ y\in Y}
 R_{(X\setminus x)\cup(Y\setminus y)}
 h_{Y\setminus y}(I\cup\{x\})\,h_{X\setminus x}(I\cup\{y\})
 \tag{4.1}
\]
is independent of the split $Q=X\sqcup Y$ into triples. Here $X\setminus x$ denotes deletion of $x$ and is a pair. In fact the original index $D$ of $r_D$ consists of the common indices and $x,y$, and each factor in its coefficient has one extra repetition, respectively $x$ and $y$.

After $R=0$, the second system follows from Section 3.3.2 of the star argument. For every five-set $Z$ and distinguished $e\in Z$, the expression
\[
\sum_{i\in Z\setminus e} h_{ei}(\bar Z)\,
 C_{i,Z\setminus\{i,j(i)\}}
 \tag{4.2}
\]
is independent of the pairing of $Z\setminus e$ with mate map $j$. Indeed the four paired indices occur singly and those outside $Z$ twice. Removing a single index $i$ gives support missing exactly $e,i$.

We prove generic injectivity of (4.1) and generic determination up to row constants in (4.2) separately. The two open conditions hold simultaneously. The arguments use parameters over rational function fields to exhibit nonzero minors. When passing to a limit in such a rank test we may normalize a hypothetical Laurent series solution to have nonzero constant term by scaling. If some known constant solutions persist we normalize in a fixed linear complement to them.

\subsection{Derivative coordinates}

Split the eight indices into $A,B$ of four each. Initially use only cross pairs $ab$, $a\in A,b\in B$, with general $h_{ab}$. In this calculation write $i,j,k$ for distinct indices in $B$ and $a,b,c,d$ for indices in $A$.

With $Z=A\cup\{i\}$ and distinguished $a\in A$, only $i$ contributes in (4.2). Varying the pairing and $a$ shows that $C_{i,T}$ for $T\subset A$ is constant. Subtract the corresponding row constant. We show that every entry with $T$ meeting $A$ now vanishes.

Fix $i,j\in B$. Put $y^i_{ab}=C_{i,\{j,a,b\}}$ and $y^j_{ab}=C_{j,\{i,a,b\}}$. On $Z=\{a,b,c,i,j\}$ with distinguished $a$, comparing with the pairing joining $i$ to $j$ gives
\[
y^i_{ab}=-\lambda_{a;bc}y^j_{ac},\qquad
 y^i_{ac}=-\lambda_{a;bc}y^j_{ab},\qquad
 \lambda_{a;bc}=h_{aj}(\bar Z)/h_{ai}(\bar Z).
 \tag{4.3}
\]
For each $a$ the three parameters for unordered pairs from $A\setminus a$ are independent generic nonzero scalars. Indeed each denominator evaluates the same functional on the product of the two fixed forms from $B\setminus\{i,j\}$ and one of the other three forms of $A$. The latter are independent on the three-space, and multiplication by a fixed nonzero product is injective. The numerators and the choices for different $a$ use separate functionals.

For fixed $a$ the equations imply either all six incident entries vanish or all are nonzero, since the bipartite graph on the two triples of entries, with matching edges omitted, is connected. The latter alternative propagates to every $a$ by the shared entries. But for distinct $a,b,c,d$ the ratios
\[
y^i_{ab}/y^i_{ac}=\lambda_{a;bd}/\lambda_{a;cd}
\]
would then multiply to one around the triangle $a,b,c$ by symmetry in the subscripts. The three right sides involve independent parameters, a contradiction for general choices.

Next take $Z=\{a,b,i,j,k\}$ with distinguished $a$. Only the index paired with $b$ can contribute, by the previous vanishings. Hence
\[
h_{ai}(\bar Z) C_{i,\{a,j,k\}}
 =h_{aj}(\bar Z) C_{j,\{a,i,k\}}
 =h_{ak}(\bar Z) C_{k,\{a,i,j\}}.
\]
Varying $b$ gives independent ratios since the complementary triples are distinct products of nonproportional linear forms on the relevant three-spaces. Thus all entries here vanish. Interchanging $A,B$ leaves only the eight possible entries $T_i=C_{i,B\setminus i}$ for $i\in B$ and their counterparts for $A$.

To kill these last entries add internal pairs in a perfect matching of each class with general functionals multiplied by a parameter $z$. Consider a normalized solution modulo row constants at $z=0$. Its only possible constant terms are the $T_i$ just described. Take $Z=A\cup\{b\}$ with $b\in B$ and distinguished $a\in A$. Denote by $a'$ the matched vertex of $a$ and put $u_i$ equal to the first-order coefficient of $C_{b,A\setminus i}$ for $i\in A$. At order one, when $i$ is paired with $b$ in (4.2), the expression
\[
h_{ab}(\bar Z) u_i+
 {\mathbf{1}}_{i=a'} h_{aa'}(\bar Z) T_{a'}
\]
must be independent of $i\in A\setminus a$. The matching coefficient is written without its factor $z$. In particular $u$ is constant on each matched pair. Comparing the equations distinguished by $a$ and $a'$ gives
\[
T_{a'}h_{a'b}(\bar Z)=T_a h_{ab}(\bar Z).
\]
For two distinct $b$ the ratios differ generically since the cross pairs differ. This forces both entries to vanish. Apply the argument to all pairs on both sides. This contradicts a nonzero normalized reduction and proves the required rank of (4.2).

\subsection{Value coordinates}

Again take two classes $A,B$ of size four. This time start with general internal pairs only. For a six-set $Q$ containing three members of each class, write $X_0=Q\cap A$, $Y_0=Q\cap B$ and $I=\bar Q$. Every mixed split consists of an internal pair from $X_0$ and an index $b\in Y_0$, against an internal pair from $Y_0$ and an index $a\in X_0$. Put $E=X_0\setminus a$, $F=Y_0\setminus b$. Only one term survives in (4.1). Thus
\[
R_{E\cup F}\,h_F(I\cup\{b\})\,h_E(I\cup\{a\})=\theta_Q
\]
for all nine choices. Comparing with the pure split $X_0,Y_0$ forces $\theta_Q=0$ unless
\[
1=\sum_{a\in X_0,\ b\in Y_0}
 \frac{h_F(I\cup\{a\})}{h_F(I\cup\{b\})}
 \frac{h_E(I\cup\{b\})}{h_E(I\cup\{a\})}.
 \tag{4.4}
\]
This is not an identity. Fix $b$ and vary $h_F$ after multiplication by $l_I$. Its three values on the forms from $X_0$ can be prescribed freely. The denominator at $b$ is a fixed nonzero linear function of these. The coefficients of the three numerator values in the sum can vary independently since they are ratios for three different $E$, each using nonproportional forms. Generically the numerator linear function is not proportional to the denominator, so the sum varies. All $R$ indexed by two members of each class therefore vanish.

For $Q=A\cup\{b,c\}$, $b,c\in B$, use the six splits $X=\{i,j,b\}$, $Y=\{k,l,c\}$, with $\{i,j,k,l\}=A$. At the internal specialization the value is
\[
R_A h_{kl}(I\cup\{b\}) h_{ij}(I\cup\{c\}).
\]
Two different unordered partitions of $A$ give generically different coefficients. Hence $R_A=0$, and likewise $R_B=0$.

Add general cross functionals multiplied by $z$. In a normalized series solution the only potentially nonzero reductions are the coordinates of type three plus one. Put $v_{b,j}$ equal to the reduction of $R_{(A\setminus j)\cup\{b\}}$, and $R$ equal to the coefficient of $z$ in $R_A$. Write $P_{ib}=h_{ib}(B\setminus b)$ for the cross functional without its factor $z$. These 16 parameters are independent. For the six splits above the order-one expression that must be constant is
\[
\begin{aligned}
 &R\, h_{kl}(I\cup\{b\}) h_{ij}(I\cup\{c\})\\
 &\quad+h_{kl}(I\cup\{j\})P_{ib}v_{b,j}
       +h_{kl}(I\cup\{i\})P_{jb}v_{b,i}\\
 &\quad+h_{ij}(I\cup\{l\})P_{kc}v_{c,l}
       +h_{ij}(I\cup\{k\})P_{lc}v_{c,k}.
 \end{aligned}
 \tag{4.5}
\]
The notation $l$ in the index set here is a fourth vertex of $A$. The two cross functionals together would have order at least two, so (4.5) includes every term at this order.

We show that (4.5) has full column rank in $R,v$ after taking differences of splits. Label $A=\{1,2,3,4\}$ and give two vertices of $B$ root $1$ and the other two root $2$, denoted $r(b)$. For a separate rank test set $P_{r(b),b}=1$ and $P_{ib}=u$ otherwise. Substitute $v_{b,r(b)}=\widetilde v_{b,r(b)}/u$, leaving the other coordinates unchanged. Every entry of the transformed matrix is regular at $u=0$ because the coefficient of this coordinate contains a nonroot parameter. Work at zero, writing $v$ also for the transformed coordinates.

In this limit a side $\{i,j,b\}$ contributes its two $v$ terms only if $\{i,j\}$ contains the root of $b$. If $i=r(b)$ its contribution is
\[
h_{kl}(I\cup\{j\})v_{b,j}+h_{kl}(I\cup\{i\})v_{b,i}.
\]
Take $r(b)=1,r(c)=2$. The two choices $\{i,j\}=\{2,3\},\{2,4\}$ miss both roots on their respective sides. The coefficients of $R$ are generically distinct, using disjoint pairs of functionals. Thus $R=0$ and the common value is zero. Taking $\{i,j\}=\{1,2\}$ gives
\[
h_{34}(I\cup\{2\})v_{b,2}+h_{34}(I\cup\{1\})v_{b,1}=0.
\]
Vary $c$ over the two vertices rooted at $2$. The two coefficient rows are generically independent. Indeed the two complementary pairs $I$ share one fixed index. After multiplying by its form, $h_{34}$ gives an arbitrary symmetric bilinear form on the restricted linear forms in three dimensions. The two varying indices give an independent pair, as do $1,2$. There exists a symmetric form pairing the two planes nonsingularly. For distinct planes take a common basis vector of the intersection with self-pairing one and pair the two remaining basis vectors by the swap matrix, with all other entries zero. Equal planes are even simpler. This works in characteristic two as well.

Consequently $v_{b,1}=v_{b,2}=0$ for all $b$, using both orientations. Now take $b,c$ with the same root. Exactly one side contains that root. Pairing the root with the other index of $\{1,2\}$ on that side gives common value zero. Pairing it instead with $3$ or $4$ kills the corresponding remaining coordinate, since its coefficient is generically nonzero. This proves full column rank at $u=0$, hence for generic parameters before the change of variables.

Apply the same rank conclusion with $A,B$ reversed. The required open conditions on the original functionals are nonempty separately, so they hold simultaneously even though the two calculations use some of the same functionals. There is no nonzero normalized reduction for $R_U$. Thus (4.1) has full column rank for general choices.

\subsection{Returning to all indices}

Apply the two rank conclusions on every eight-set. The finitely many open conditions intersect by the surjectivity in Section 4.1 and irreducibility. Every four-set is covered, and for fixed $i$ any two triples avoiding it occur with $i$ in some eight-set. This proves the rank lemma on the special space of perturbations and hence for general $G$ by minors. The remaining steps of the star argument apply unchanged. In particular there are $n+1=6$ forms available in each linear relation used there, more than the five distinct indices needed for the auxiliary product. This proves the theorem. $\square$

\section[Five variables in degree seven]{Five variables in degree seven}

We now prove the small tangent space assertion for $n=5$, $s=4$, in every characteristic. We use the star configuration reduction and the two local systems (4.1) and (4.2) of the five-variable argument, with seven indices instead of eight. Here $m=7$. Each $h_{ij}$ is an arbitrary symmetric bilinear form on the three-dimensional space of restricted linear forms obtained by setting $l_i=l_j=0$. Write $h_{ij}(u,v)$ for its value on $l_u,l_v$. Any three of the other five forms are independent. Formula (5.1) uses a singleton complement $I$, and (5.2) a two-element complement. Their derivations do not change.

Let $A,B$ have sizes four and three respectively. A statement about general choices below is a nonempty open condition. We may verify different rank conditions on different specializations because the parameter space is irreducible.

\subsection{The derivative system}

Begin with general cross pairs only. For a row indexed by a member of $B$, the argument using four opposite vertices in Section 4.2 of the five-variable proof applies unchanged. For clarity, the three ratios there for a fixed center in $A$ and two row indices in $B$ are still independent. The complementary pairs are the product of the sole unused form of $B$ with one of three independent forms of $A$. This gives the same triangle argument for triples of type two in $A$ and one in $B$. The equations for triples with one in $A$ again have varying ratios. There are no triples entirely in $B$ avoiding the row index. Thus all these rows are constant.

For rows indexed by $i\in A$, subtract their entries on the triple $B$ as row constants. For distinct $i,j\in A$ set
\[
Y^i_{ij,c}=C_{i,\{j\}\cup(B\setminus c)},\qquad
 \lambda_{c;ij}=\frac{h_{cj}(A\setminus\{i,j\})}{h_{ci}(A\setminus\{i,j\})}
 \quad(c\in B).
\]
Here a two-set as argument denotes evaluation on its two letters. On the five-set $\{i,j\}\cup B$ the same pair comparisons as in (4.3) of the five-variable argument give
\[
Y^i_{ij,c}=t_{ij}/\lambda_{c;ij},\qquad
 Y^j_{ij,c}=-t_{ij}\lambda_{c;ij}/\prod_{b\in B}\lambda_{b;ij}
 \tag{5.1}
\]
for one scalar per unordered pair, with either fixed ordering. Indeed these values satisfy the six comparisons and those comparisons connect the six entries by nonzero ratios. For each fixed $c,i$ the three denominator evaluations as $j$ varies are independent cross terms on a basis. Thus the three ratios per unordered pair are freely variable, independently over pairs.

Fix three indices $i,j,k$ in $A$, writing $l$ for the fourth. For a distinguished $a\in B$, take the five-set $\{i,j,k\}\cup (B\setminus c)$ with $c\in B\setminus a$. Put
\[
g_{i,c}=h_{ai}(l,c),\qquad Z_i=C_{i,\{a,j,k\}},
\]
and use the corresponding definitions for $j,k$. If $i$ is paired to the other member of $B$ in this five-set, expression (4.2) of the five-variable argument is
\[
g_{i,c} Z_i+g_{j,c}Y^j_{ji,c}+g_{k,c}Y^k_{ki,c}.
 \tag{5.2}
\]
It must be unchanged by permuting $i,j,k$.

We explain why these comparisons force the three scalars in (5.1) to vanish on this triangle. First keep the ratios in (5.1) general and fixed. For a fixed distinguished $a$ there are two choices $c_1,c_2$ of $c$. In the basis given by $l_i$'s three opposite classmates (the forms indexed by $A\setminus i$), the two values $h_{ai}(l,c_1),h_{ai}(l,c_2)$ can be varied by the still free diagonal entry $h_{ai}(l,l)$. Either value can be made zero with the other nonzero for general fixed cross terms. Indeed both coefficients of this diagonal entry are nonzero by general position, and the two linear forms in the three entries of the $l$ row are independent. The choices are independent over $i$ and over $a$.

For this $a$ make $g_{i,c_2}=g_{j,c_2}=0$ and $g_{k,c_1}=0$, with the complementary entries nonzero. The $c_2$ comparison between pairing $i$ and pairing $j$ gives
\[
Y^k_{ki,c_2}=Y^k_{kj,c_2}.
\]
At the other two distinguished vertices in $B$ use the same specialization with $i$ and $j$ respectively as the isolated row in place of $k$. This gives three scalar equations around the triangle. A nonzero solution requires the product of the three ratios between opposite ends of each edge to equal one, since zero on one edge propagates to the others. By (5.1) each such ratio, up to inversion, is
\[
-\frac{\prod_{b\in B}\lambda_{b;ij}}
 {\lambda_{c;ij}\lambda_{c';ij}}
\]
for some $c,c'$. Each is nonconstant even if $c=c'$, and independent across edges. Thus only the zero scalars work. In the same specialization $Z_i,Z_j,Z_k$ must vanish for each $a$. Indeed after (5.1) vanishes the three products $g_{i,c}Z_i,g_{j,c}Z_j,g_{k,c}Z_k$ are equal for both choices of $c$, and the chosen zero pattern forces all $Z$ to be zero. This proves full rank on this local system. Intersect over the four choices of triangle.

The only remaining normalized entries are $C_{i,A\setminus i}$ for $i\in A$. Add a first-order perturbation on a perfect matching of $A$. The last argument of Section 4.2 of the five-variable proof uses only two vertices of $B$ to vary the ratios, hence applies verbatim with three. It kills these last entries. This proves the derivative assertion.

\subsection{The value system}

Begin with general internal pairs. As in Section 4.3 of the five-variable proof, the six-sets with three vertices of each type force every two-plus-two value to vanish. In the ratio comparison there the singleton complement now gives an arbitrary linear functional after multiplication by its form. The same three independent coordinates give the strict rank test. The six-sets $A\cup\{b,c\}$ then force $R_A=0$ by varying the partition of $A$. Add a perturbation $z h_{ib}$ on the cross pairs. As before, work with a normalized hypothetical series solution and denote its reduction by the same letters when there is no ambiguity.

\subsubsection{Three in $A$ and one in $B$}

We use (4.5) of the five-variable argument. Here $I$ is the singleton $\{d\}=B\setminus\{b,c\}$ and $P_{ib}=h_{ib}(B\setminus b)$. The variables are $R$, the coefficient of $z$ in $R_A$, and $v_{b,j}$, the reductions of $R_{(A\setminus j)\cup\{b\}}$. Label $A=\{1,2,3,4\}$ and $B=\{p,q,r\}$. Give $p,q$ root $1$ and $r$ root $2$. Apply the same substitution $P_{ib}=1$ at the root and $u$ otherwise, scaling the root coordinate by $1/u$. In the regular limit $u=0$ a side contributes its $v$ terms only if its pair contains its root. For a side with root $i$, companion $j$ and remaining pair $kl$, its contribution is
\[
h_{kl}(d,j)v_{b,j}+h_{kl}(d,i)v_{b,i}.
\]

As before, opposite roots give $R=0$ by comparing the two splits missing both roots. For either $b=p,q$, use the pair of vertices $b,r$ in $B$. The common value is zero. Putting $\{1,2\}$ on the $r$ side forces $v_{r,1}=v_{r,2}=0$ by varying $b$. The two rows of $h_{34}$ on $p,q$ paired with $1,2$ are generically independent by the nonsingular pairing argument of Section 4.3 of the five-variable proof. Putting $\{1,2\}$ on the $b$ side gives
\[
h_{34}(d,2)v_{b,2}+h_{34}(d,1)v_{b,1}=0,\qquad d=B\setminus\{b,r\}
\]
where a singleton is identified with its vertex.

For the same-root pair $p,q$ denote the common value by $\theta$. For each $b=p,q$ the three choices of companion $j=2,3,4$ give
\[
h_{kl}(r,j)v_{b,j}+h_{kl}(r,1)v_{b,1}=\theta,\qquad
 \{k,l\}=A\setminus\{1,j\}.
\]
Together with the preceding equation these determine the four coordinates at $b$ as multiples of $\theta$. In particular $v_{b,1}$ is a nonzero multiple, by generic independence of the rows of $h_{34}$ paired with $1,2$ at $d,r$.

Return to the opposite-root pair $b,r$ and put $\{1,3\}$ on the $b$ side. The equations are
\[
h_{24}(d,3)v_{b,3}+h_{24}(d,1)v_{b,1}
 + h_{13}(d,4)v_{r,4}=0,\qquad b=p,q .
\]
The first two terms combine to a generically nonzero multiple of $\theta$. Indeed the rows of $h_{24}$ at $d,r$ against $1,3$ can be taken independent. After fixing $h_{34}$, one can vary the row at $d$ while keeping the row at $r$ fixed so the indicated combination is nonzero. More explicitly the possible changes of the row at $d$ include every functional on the plane spanned by $1,3$, since the form at $r$ lies outside that plane and the changes may be taken symmetric on the quotient by $r$. These two multiples are independent of $h_{13}$. The two coefficients $h_{13}(d,4)$ vary freely since the two choices of $d$ are independent modulo $1,3$. Hence $\theta=v_{r,4}=0$. All $p,q$ coordinates vanish, and using companion $4$ instead of $3$ gives $v_{r,3}=0$. This proves generic full column rank before specialization.

\subsubsection{One in $A$ and three in $B$}

Write $w_i$ for the reduction of $R_{\{i\}\cup B}$. On the six-set missing $l\in A$, let $\theta_l$ denote the common value of the first-order terms. Write $V_{ij,cd}$ for the coefficient of $z$ in $R_{\{i,j,c,d\}}$. For the split $\{i,j,b\}$ against $\{k,c,d\}$, where $A=\{i,j,k,l\}$ and $B=\{b,c,d\}$, the first-order equation after Section 4.2.1 is
\[
h_{cd}(l,b)h_{ij}(l,k)V_{ij,cd}
 + h_{cd}(l,j)h_{ib}(l,k)w_i
 + h_{cd}(l,i)h_{jb}(l,k)w_j
 =\theta_l .
\]
Divide by $h_{cd}(l,b)$ and subtract the equation interchanging $k,l$. The first term cancels by symmetry. With
\[
D_b(x)=h_{cd}(l,x)/h_{cd}(l,b)-h_{cd}(k,x)/h_{cd}(k,b)
\]
the result is
\[
\frac{\theta_l}{h_{cd}(l,b)}-\frac{\theta_k}{h_{cd}(k,b)}
 = D_b(j)h_{ib}(l,k) w_i+D_b(i)h_{jb}(l,k) w_j .
 \tag{5.3}
\]
To verify full rank in $\theta,w$, first set $h_{ib}(l,k)=0$ for every $i$ and the two choices $b=p,q$. This condition for all $l,k$ is permitted, since we are checking this system separately. For every pair $l,k$, the two left-hand rows are generically independent by variation of the distinct internal functionals. Thus all $\theta_l$ vanish. For $b=r$ the three values $h_{ir}(l,k)$ as $\{l,k\}$ ranges over pairs of $A\setminus i$ are freely specifiable as off-diagonal entries on a basis. Orient the six edges $ij$ of the complete graph on $A$ so each vertex has an outgoing edge, for example by orienting a four-cycle cyclically. For each $i\to j$ keep the coefficient $h_{ir}(l,k)$ nonzero and set $h_{jr}(l,k)=0$. This is a consistent specification because $\{l,k\}$ determines the opposite pair. Each $D_r(j)$ is generically nonzero by the same two-plane pairing argument applied to $l,k$ and $j,r$. Hence every $w_i$ vanishes.

The two full rank tests are open conditions on the original choices, which can be imposed simultaneously. We have eliminated every possible nonzero reduction, proving the value assertion. The rank lemma and then Sections 3.4--3.5 of the star configuration argument give the theorem. $\square$

\section[Quintics away from characteristic two]{A five-variable quintic for the small tangent space condition}

\textbf{Theorem.} In five variables a general quintic satisfies the Iarrobino--Kanev small tangent space condition over every algebraically closed field of characteristic different from two.

The variables are indexed by $\mathbb Z/5$. All subscripts in this indexing set are reduced modulo five, regardless of field characteristic. We view a quintic as a functional on degree-five monomials by contraction. Work first over the rational function field with parameter $t$, extended to contain the fourth roots of unity. Give value one to all monomials of the form
\[
x_u x_{u+i}^2 x_{u-i}^2 \qquad(i\ne0)
\]
and value $1+1/t$ to the product of all five variables. Give zero to everything else. Denote this functional by $F$.

Write $K$ for the kernel of the contraction from cubics to the dual of quadrics. We prove $\dim S_6/K^2=5$. By the star configuration argument, Section 3.5, for general forms the first contractions of a functional in the next degree cannot all be translations unless that functional is zero. The proof there applies in dimension five as well. Thus full middle rank, the degree-six rank and independence of translations suffice, by intersecting nonempty open sets. The use of a parameter to give a nonzero minor proves nonemptiness over the original algebraically closed field too.

\subsection{Kernel and grades}

Assign weight $i$ to $x_i$, additively modulo five. The support of $F$ has weight zero, so the kernel and its square are graded by weight. Translation of the indices by $u$ preserves $F$ and shifts weight in degree $j$ by $ju$. Thus it suffices to handle weight zero both for the middle contraction and for its squared kernel in degree six.

Write $x=x_0$. At weight zero the cubics are $x^3$, the two distinct $x x_i x_{-i}$ and the four $x_i^2x_{-2i}$. Put
\[
Y_i=x_i^2 x_{-2i}-t x x_i x_{-i}\qquad(i\ne0).
\]
The weight-zero quadrics are $x^2,x_1x_{-1},x_2x_{-2}$. The two cubics $x x_i x_{-i}$ have contraction coordinates $(0,1,1+1/t)$ and $(0,1+1/t,1)$. Each $Y_i$ gives $(1,-t,-t)$. Hence the middle map is onto. Its weight-zero kernel is spanned by $x^3$ and the differences of the $Y_i$. All other kernels are index translates.

Take a functional on weight-zero sextics annihilating products of kernel cubics. We bound its dimension by writing the value of each monomial under this functional with a capital letter. For $i\ne0$ put
\[
a=x_i,\quad b=x_{2i},\quad c=x_{-i},\quad d=x_{-2i}.
\]
For a subscript $i$, multiplication of the index by two rotates $(a,b,c,d)$ to $(b,c,d,a)$. These are all the weight-zero sextic types, grouped by their orbit lengths.
\[
\begin{array}{c|cccc}
1 & E=x^6 & F_*=x^2abcd\\
2 & A_i=x^4ac & B_i=x^2a^2c^2 & C_i=a^3c^3 & D_i=a^2c^2bd\\
4 & G_i=a^5x & H_i=a^4d^2 & I_i=a^4bc & J_i=x^3a^2d\\
4 & K_i=x^2a^3b & L_i=a^3b^2d & M_i=xa^3cd & N_i=xa^2b^2c
\end{array}
\]
These monomials are distinct within the indicated orbit lengths and number $2+8+32=42=\dim S_6/5$.

The products of pure cubes give $E=C_i=0$. Products $x^3(Y_i-Y_j)$ give $J_i=Z+t A_i$ with $Z$ independent of $i$. For the translate of the four $Y$'s centered at $i$, in the order of steps $i,-i,2i,-2i$, write
\[
P=(b^2c-tabx,\ x^2d-tabx,\ d^2b-tacd,\ c^2x-tacd).
\]
Let $\bar P$ be the translate centered at $-i$ obtained by interchanging $a,c$ and $b,d$. The four values of $a^3\bar P$ must coincide, giving
\[
K_i=H_i,\qquad G_i=L_i=H_i+t(I_i-M_i).
 \tag{6.1}
\]

\subsection{Two additive matrices}

The matrices of values $Y_iY_j$ and $P_u\bar P_v$ must each have entries of the form row constant plus column constant. Indeed differences times differences annihilate the functional. Equivalently all alternating rectangle sums are zero. We exploit the rotation of order four, which preserves the equations. Since the characteristic is different from two, we can work separately in the four eigenspaces. Use $\lambda^4=1$ and write each value at index $2i$ as $\lambda$ times its value at $i$. From now on take $i=1$ and drop subscripts on capital letters. In particular $A,B,D$ vanish if $\lambda^2=-1$, and $F_*,Z$ vanish unless $\lambda=1$.

For the first matrix the diagonal, opposite and next entries in row $i$ are respectively
\[
H-2tM+t^2B,\qquad D-t(1+\lambda^2)M+t^2B,\qquad
 L-t(1+\lambda^{-1})N+t^2F_* .
 \tag{6.2}
\]
In a symmetric additive matrix twice an entry is the sum of its two diagonal entries. The second matrix $R$ has $R_{vu}=\lambda^2 R_{uv}$. For transparency here is the full upper triangle obtained by multiplying the displayed four cubics against their opposite translates and using (6.1).
\[
\begin{array}{c|l}
11&\lambda D-t(\lambda+\lambda^{-1})N+t^2F_*\\
12&\lambda H-t\lambda N-t\lambda J+t^2F_*\\
13&\lambda I-t\lambda L-t\lambda M+t^2N\\
14&(1+t^2)N-t\lambda L-tH\\
22&\lambda A-t(\lambda+\lambda^{-1})J+t^2F_*\\
23&\lambda B-tF_*-t\lambda M+t^2N\\
24&J-tF_*-tH+t^2N\\
33&-2t\lambda D+t^2D\\
34&\lambda^{-1}N-t\lambda D-tM+t^2D\\
44&B-t(1+\lambda^2)M+t^2D
\end{array}
\tag{6.3}
\]
For example $P_1\bar P_3=b^4cd-tab^3c^2-tab^3dx+t^2a^2b^2cx$ gives the third row of the table.

\subsection{Solving the four systems}

\textbf{Odd rotation characters.} Suppose $\lambda^2=-1$. Then $A=B=D=J=F_*=0$. The second matrix is skew-symmetric, so $R_{uv}=R_{u4}-R_{v4}$. The three comparisons for $12,13,23$ give
\[
\begin{gathered}
\lambda H+t\lambda L=(1+t\lambda)N,\\
\lambda I-t(1+\lambda)M+tH=(1+\lambda)N,\\
tH-t(1+\lambda)M=\lambda N .
\end{gathered}
\]
Consequently $N=\lambda I$. The next-entry comparison of (6.2) gives
\[
H=t(\lambda-1)(I-M),\qquad L=t\lambda(I-M).
\]
Writing $V=I-M$, the first and last equations become
\[
\begin{gathered}
(t(\lambda-1)+t^2\lambda)V=(1+t\lambda)I,\\
(t(1+\lambda)+t^2(\lambda-1))V+(1-t(1+\lambda))I=0 .
\end{gathered}
\]
The determinant in $V,I$ has linear term $2\lambda t\ne0$. Everything vanishes.

\textbf{Even rotation characters.} Now $\lambda=\pm1$. The opposite-entry comparison in (6.2) gives $D=H$. From $R_{11}-2R_{12}+R_{22}=R_{33}-2R_{34}+R_{44}=0$ we obtain
\[
A=H,\qquad B=2\lambda N .
\]
Use the four remaining comparisons
\[
\begin{gathered}
R_{13}-R_{14}=R_{23}-R_{24},\quad  R_{13}-R_{23}=R_{11}-R_{12},\\
R_{13}-R_{14}=R_{33}-R_{34},\quad  R_{11}+R_{33}=2R_{13}.
\end{gathered}
\]
In this order they give
\[
\begin{aligned}
 &\lambda I-3N+J=0,\\
 &I-tL-B+tF_*+tN-tJ=0,\\
 &\lambda I+(\lambda-1)N+t(1+\lambda)(H-M)=0,\\
 &(\lambda+t^2-2t\lambda)H-2t\lambda N+t^2F_*
      -2\lambda I+2t\lambda L+2t\lambda M-2t^2N=0 .
\end{aligned}
\tag{6.4}
\]

If $\lambda=-1$, then $J=tH$, $F_*=0$ and (6.2) gives $L=0$. By (6.4) we have $I=-2N$, $N=tH$, $M=I+H/t$. The last row becomes
\[
(-3-2t+7t^2-2t^3)H=0.
\]
This polynomial is nonzero in every odd characteristic. Hence this eigenspace is zero.

If $\lambda=1$, then (6.2) gives $tF_*=2(1+t)N-I-M$. Substituting in (6.4) gives
\[
\begin{gathered}
J=3N-I,\qquad M=t(I-L),\qquad H=M-I/(2t),\\
(1-t)^2H-(2-t)I+(t-2)M=0.
\end{gathered}
\]
Using $L=H+t(I-M)$ gives
\[
(1+t-t^2)M=(1/2+t-t^2)I.
\]
Eliminating $M,H$ from the last comparisons yields
\[
(2t^3-t^2-3t-1)I=0 .
\]
Thus $I=M=H=L=0$. Only $N$ is free, so the weight-zero annihilator has dimension at most one.

Finally the translation $D_{\xi}F$ in the $x$ direction is nonzero there, since it has value one on $N_1=xa^2b^2c$. The index translations give one in each weight space. This proves independence and dimension five, finishing the proof. $\square$

\section[Quintics in characteristic two]{Five-variable quintics in characteristic two}

\textbf{Theorem.} The general divided-power quintic in five variables over an algebraically closed field of characteristic two satisfies the small tangent space condition of Iarrobino and Kanev.

The example will be a perturbation of a cyclic quintic. Its initial kernel has a relation among products. Differentiating this relation obstructs an extra direction which survives the initial rank calculation. Throughout, forms mean linear functionals on the polynomial ring by contraction.

\subsection{The cyclic kernel}

Use variables $x,a,b,d,c$ with indices $0,1,2,3,4$ modulo five, denoted also by $x_i$. The involution denoted by a bar negates the indices. Give a monomial weight equal to the sum of its indices modulo five. Over the rational function field with parameter $s$, put $t=s^2$. Give the quintic $f$ value one on the five monomials $x_i x_{i-1}^2 x_{i+1}^2$, value $s$ on $xabcd$ and zero elsewhere. These monomials have weight zero.

The middle map sends a cubic $A$ to the functional $q\mapsto f(Aq)$ on quadrics. On cubics of weight zero its coordinates are taken against $x^2,ac,bd$. The images of $b^2a,xbd,a^2d$ are $(1,0,0),(0,s,0),(0,0,1)$ respectively, and the image of $xac$ is $(0,1,s)$. The remaining cubics are their inverse partners and $x^3$ which maps to zero. The kernel here has basis $x^3,P_0,Q_0,R_0$ in the first row below. Translating indices by $i$ shifts cubic weight by $3i$, preserves the pairing and gives the other kernel bases $x_i^3,P_i,Q_i,R_i$. We label nonzero centers by their variables. The table gives the centers $0,a,b$. Apply the bar to get the rows for $c,d$.
\[
\begin{array}{c|lll}
 &P&Q&R\\ \hline
0& xbd+t a^2d+s xac& xbd+t c^2b+s xac& b^2a+d^2c\\
a& acd+t b^2c+s abx& acd+t x^2d+s abx& d^2b+c^2x\\
b& bcx+t d^2x+s abd& bcx+t a^2c+s abd& c^2d+x^2a
\end{array}
\]
Thus the middle map is onto. Write $K$ for its kernel. We study functionals $B$ on weight-zero sextics annihilating all products in $K^2$ of that weight.

The following symbols stand for the values of $B$ on monomials, with subscript $a$ given by the displayed formulas. Rotating $(a,b,c,d)$ to $(b,c,d,a)$ rotates subscripts the same way. No invariance of $B$ is assumed.
\[
\begin{array}{c|llll}
1&E=x^6&F=x^2abcd\\
2&A_a=x^4ac&B_a=x^2a^2c^2&C_a=a^3c^3&D_a=a^2c^2bd\\
4&G_a=a^5x&H_a=a^4d^2&I_a=a^4bc&J_a=x^3a^2d\\
4&K_a=x^2a^3b&L_a=a^3b^2d&M_a=xa^3cd&N_a=xa^2b^2c
\end{array}
\]
The first column is the orbit length. The $42$ monomials exhaust weight zero by the bijections between weights induced by index translations in degree six.

\subsection{Equations on the initial kernel}

All equations in this section follow by evaluating products in the displayed kernel. We list the entries so the elimination can be performed in characteristic two without dividing by two. In every equation also take the bar, interchanging subscripts $a,c$ and $b,d$.

The products of pure cubes give $E=C_a=C_b=0$. Products involving a cube and one of $P,Q,R$ give
\[
\begin{aligned}
 tJ_a&=A_b+s A_a,\qquad J_b=J_d,\\
 K_a&=H_a,\qquad I_a=tH_a+s M_a,\qquad G_a=L_a,\\
 K_b&=H_b,\qquad M_b=tL_b+sI_b,\qquad G_b=L_b .
\end{aligned}
\tag{7.1}
\]
In particular $J_a=J_c$. Write
\[
U=M_a+M_c,\quad V=M_b+M_d,\quad S=N_a+N_c,\quad T=N_b+N_d .
\]
The squares of $P_0,Q_0,R_0$ give
\[
B_b+t^2H_a+t B_a=0,\qquad H_a=H_c,\quad H_b=H_d.
\]
Set $H=H_a$, $H'=H_b$. The $P_0Q_0,P_0R_0$ entries are
\[
B_b+t T+t^2D_a+st U+t B_a=0,\qquad
 V+t(L_a+L_d)+s S=0 .
\tag{7.2}
\]
In particular $L_a+L_c=L_b+L_d$, denoted by $Y$.

The two tables below give values of products with the indicated first center and opposite second center, so $PQ$ in the first table means $P_a Q_c$. All entries vanish. Each table and its bar cover the entire matrix. We have used (7.1), the cube products and the square equations.
\[
\begin{array}{c|l}
a&\\\hline
 PP&D_a+tY+t^2D_b+s S+st T+tF\\
 PQ&D_a+t(F+L_b)+t^2H'+s S+st(J_b+N_b)+tF\\
 PR&D_b+M_a+t(I_b+N_a)+s(M_b+H)\\
 QQ&D_a+t^2A_b+s S+tF\\
 QR&D_b+M_a+t(B_b+J_a)+s(M_b+H)\\
 RR&T+B_a
\end{array}
\]
\[
\begin{array}{c|l}
b&\\\hline
 PP&F+t^2 B_b+s T+st V+t D_b\\
 PQ&F+t(M_c+H')+t^2N_c+s T+st(D_a+M_d)+tD_b\\
 PR&N_a+J_c+t(N_d+J_d)+s(L_a+F)\\
 QQ&F+tU+s T+tD_b\\
 QR&N_a+J_c+t(I_a+B_a)+s(L_a+F)\\
 RR&D_a+A_a
\end{array}
\]
For example, multiplying $P_b=(bcx+t d^2x+s abd)$ by $Q_d=(adx+t c^2a+s cbd)$ gives the second row of the latter table.

\subsection{Reduction to one possible extra value}

The $a$ table gives $B_a=T$. Add each specified entry to its bar. The $a$ entries $QR,PQ$ give $U=sV$, $Y=sT$. Adding the two resulting equations from the $b$ entries $PR,QR$ gives $T=sU$ by (7.1), and $PR$ gives $S+t T+s Y=0$, so $S=0$. The $a$ entry $PR$ and its bar now give $I_b=I_d$. Thus $V=tY$ by (7.1). Since $T=tV$ and $Y=sT$, we get $(1+st^2)V=0$, forcing
\[
V=U=S=T=Y=0 .
\]
By (7.2) all four $L$ values agree. The $b$ entries $PP,QQ$ give $B_b=0$ and $F=tD_b$. Hence $H=0$ and by (7.2) also $D_a=0$. The $b$ entry $RR$ gives $A_a=0$, and the $a$ entry $QQ$ gives $A_b=F/t$.

By (7.1) we have $J_a=F/t^2$. Write
\[
M=M_a,\quad W=M_b,\quad L=L_a,\quad I=I_b,\quad N=N_a.
\]
The $a$ entries $QR,PR$ give $M=sW$ and $I+N=J_a$. From $QR,PR$ at $b$,
\[
I+st M+s(L+F)=0,\qquad J_b+N_b=s M .
\]
From $PQ$ at $a$ and then $PQ$ at $b$,
\[
H'=L/t+M,\qquad L/t+tN+s W=0 .
\]
Using $W=tL+sI$ and $N=F/t^2+I$ in the latter equation yields
\[
(1+st^2)L=F.
\]
Substitute this and $M=s(tL+sI)$ into $I+st M+s(L+F)=0$. The result is $(1+st^2)I=0$. Consequently
\[
I=0,\qquad W=tL,\qquad M=stL,\qquad F=(1+st^2)L .
\tag{7.3}
\]
All entries are now determined by $L$ and $N_b$. In particular the subspace with $L=0$ has dimension at most one. It contains the translation in the $x$ direction, the functional $q\mapsto f(\partial_x q)$, by the product rule. This translation has $N_b=1$ and $L=0$.

\subsection{A perturbation at one variable}

Add to $f$ the functional taking value $\epsilon$ on $a^5$ and zero on other monomials. This only changes the kernel basis vector $a^3$, replacing it by
\[
a^3+\epsilon d^2 b .
\]
Indeed $d^2 b$ is the translate of $b^2a$ at center $a$, dual to the $a^2$ coordinate, and $a^3$ is the only basis vector affected by the new functional. Surjectivity persists.

Suppose a functional annihilates the perturbed products over the power series ring. Use lower index zero in parentheses for the reduction at $\epsilon=0$, so $L_{(0)}$ is the common $L$ from Section 7.3 for the reduction. Put $l=\epsilon L_{(0)}$ and work modulo $\epsilon^2$. The cube product $a^3 c^3$ now gives $C_a=l$ since $d^2bc^3$ has value $L_c$. In (7.1) the modified equations needed below are
\[
I_a=t H_a+s M_a+l/t,\qquad K_a=H_a .
\tag{7.4}
\]
In fact $d^2b$ against $P_c$ gives $D_b+t I_d+s M_d$ which reduces by (7.3) to $L_{(0)}/t$. Against $P_c+Q_c$ it gives $t(I_d+B_b)$ reducing to zero. The equation on $G_a$ will not be used. All other cube equations, in particular the ones with $c^3$ against $P_a,Q_a,R_a$, are unchanged.

In the tables the only alteration is an additional term $t^2l$ in $QQ$ at $b$, coming from $t^2 a^3 c^3$. Here the $I$ symbols still denote monomial values, so the correction in (7.4) is used only when eliminating them. Equations (7.2) and the square equations remain unchanged.

Repeat the sums with inverse partners in Section 7.3. They give
\[
\begin{gathered}
B_a=T,\quad U=sV,\quad Y=sT,\\
T=sU+l/t,\quad S=0,\quad I_b=I_d,\quad V=tY.
\end{gathered}
\]
The correction in $T$ arises from $I_a+I_c=sU+l/t$ in the $b$ entry $QR$. Hence
\[
(1+st^2)T=l/t.
\tag{7.5}
\]
Adding $PP,QQ$ at $b$ gives $B_b=l$. The first equation in (7.2) now gives
\[
D_a=l/t^2+sU/t=l/t^2+stT .
\]
On the other hand add $PP$ at $a$ to $t$ times $PP$ at $b$. Using $Y=sT$ and $V=tsT$ gives
\[
D_a=t^3 l+stT+st^2 V=t^3 l+stT+t^4 T .
\]
Equating the two expressions and using (7.5) yields
\[
\big((1+t^5)(1+st^2)+t^5\big)l=0.
\]
The prefactor is nonzero over the rational function field, by its constant term. Thus every reduction has $L_{(0)}=0$.

\subsection{Passing to the general form}

If the annihilator of weight-zero products had dimension greater than one over the Laurent series field, imposing $N_b=0$ would still leave a nonzero solution. Multiplying by a power of $\epsilon$ to obtain an integral solution with nonzero reduction would contradict Sections 7.3--7.4. Thus the annihilator has dimension one, generated by the translation in the $x$ direction.

The middle map and product ranks are tested by minors on the chart of full middle rank. This gives a nonempty open condition on the space of quintics supported at weight zero, with the indicated nonzero translation. Translating indices by a constant preserves that space and permutes the five weights transitively in degree six. Thus the five nonempty open conditions intersect there. For a form in the intersection the annihilator of all products of middle kernel cubics has dimension five and is generated by translations, which have distinct weights. The same conclusion holds on a nonempty open in the full quintic space by minors and the product rule.

Finally, the star configuration argument, Section 3.5 applies in dimension five to give the open condition excluding a prolongation of these translations to degree seven. Intersecting the two opens proves the asserted condition. $\square$

\subsection{An independent integer certificate for quintics}

We give a second route through both Sections 6 and 7. It uses five small integer determinants of product matrices. This permits a check independent of the rotation-character elimination and of the first-order obstruction in characteristic two. The data below specify all entries by short recurrences.

Let $\mathcal W(r,j)$ be the lexicographically ordered list of weakly increasing $r$-tuples in $\{0,1,2,3,4\}$ with sum $j$ modulo five. Tuple multiplication concatenates and sorts. Positions in every list and matrix in this subsection start at one. For a seed $a$, put $u_0=a$ and take the least nonnegative residues
\[
u_i=16807u_{i-1}\bmod 2147483647 .
\]
On the $i$-th tuple of $\mathcal W(5,0)$ assign $f_i=(u_i\bmod 5)-2$, and give all other tuples value zero. The recurrence is only an economical way to specify small integers. No statistical property of its output is needed.

For each $j=0,\ldots,4$ form a $3$ by $7$ matrix with rows indexed by $\mathcal W(2,-j)$ and columns indexed by $\mathcal W(3,j)$, entry $f(BC)$ for row $B$ and column $C$. Denote the matrix by $C_j$ and let $P_j$ be the ordered triple of pivot positions. Use $(1,2,3)$ throughout for seeds one through four. For seed nineteen use, in increasing order of $j$,
\[
(1,2,3),\ (1,3,4),\ (2,3,4),\ (1,2,4),\ (1,2,5).
\]
Write $M_j$ for the three pivot columns and $\delta_j=\det M_j$. For each nonpivot column $i$ in increasing order form a cubic $q_{j,i}$ with coefficient $\delta_j$ at $i$ and coefficient vector
\[
-\operatorname{adj}(M_j)C_j[:,i]
\]
at the pivot positions, zero elsewhere. Here the colon means all rows. These are kernel vectors over the integers, and a basis in each weight whenever the corresponding determinant is invertible.

Form a $42$ by $42$ table $T$ with columns $\mathcal W(6,0)$. Its first ten rows are the coefficient vectors of the products of the four weight-zero cubics in weakly increasing pairs, taken lexicographically. Then use the sixteen products from weights $(1,4)$ and finally the sixteen from weights $(2,3)$, in each case with the second factor varying fastest. Delete row $r$ and column $c$ as specified below and write $D$ for the resulting determinant. Put $H=|D\delta_0\cdots\delta_4|$. The last column records the running greatest common divisor of the $H$'s, starting with the third row.

\[
\begin{array}{c|r@{\,}r@{\,}r@{\,}r@{\,}r|cc|c}
 a&\delta_0&\delta_1&\delta_2&\delta_3&\delta_4&r&c&\gcd\\ \hline
 1&7&-4&-6&-6&-4&42&26&\\
 2&-14&-2&14&14&-2&42&26&\\
 3&9&-1&-8&-8&-1&42&25&2^{80}\\
 4&-9&-2&1&1&-2&42&26&2^{32}\\
 19&-3&-5&-1&-1&-1&37&25&1
\end{array}
\]
For reproducibility, here are further details of the integer calculation. The rows of $T$ can be filled by starting with zero and, for each of the sixteen pairs of positions from the two supports (including positions with zero coefficient), adding the product of the coefficients to the column indexed by the sorted union. For a square array $E$ after deletion, initialize $b=1$ and repeat for $i=1,\ldots,40$. Swap the first remaining row having nonzero entry in column $i$ into position $i$. If none exists return zero. For $u,v>i$ replace
\[
E_{uv}\ \longleftarrow\
 (E_{ii} E_{uv}-E_{ui} E_{iv})/b,
\qquad b_{\rm next}=E_{ii}.
\]
Set $b=b_{\rm next}$ after the entire rectangle has been updated. Return $|E_{41,41}|$. This is fraction-free elimination \cite{Bareiss}. To see why the divisions are exact, after eliminating $i-1$ positions each remaining entry is the minor on the first $i-1$ rows and columns bordered by the indicated row and column, in the current row order. Applying the two-by-two determinant identity to the Schur complement of the common leading block gives the recurrence. Equivalently the four bordered minors have determinant equal to the common minor times the doubly bordered one. The initial common minor is the empty determinant one. As intermediate checks, for the fourth and fifth seeds in the table the absolute determinants $|D|$ are respectively
\[
\begin{gathered}
26051832090454929137939208502656368640,\\
516919936097960412388828857421875.
\end{gathered}
\]

No prime divides all five $H$'s. Thus in every characteristic at least one seed gives full middle rank and a product rank of at least $41$ in weight zero. A nonzero translation in that weight is a separate open condition on the same affine space of weight-zero quintics. For example the value on $x^2abcd$ would use a factor of two, which is unsuitable in characteristic two. Instead take $xa^2b^2c$ with indices $0,1,2,4$ respectively and give $a^2b^2c$ coefficient one. Differentiating with respect to $x$ then gives one in every characteristic. Intersect the two opens. Permuting the five indices by a shift preserves the space of weight-zero quintics and acts transitively on the weights of sextics. Intersecting the five translates of the open now gives the required dimension and translation basis. The next-degree test of Section 3.5 completes this alternative proof. The calculation does not require that any individual seed have the asserted ranks in all five weights.

\section[Four variables]{Four variables at large and small odd degrees}

\textbf{Theorem.} There is an absolute $s_0$ such that, over every algebraically closed field and for each $s\ge s_0$, the general divided-power form $F$ of degree $2s-1$ in four variables is compressed and satisfies
\[
\dim (S/I_F^2)_{2s}=4,\qquad (S/I_F^2)_{2s+1}=0 .
\]
Here $I_F$ is its apolar ideal in the polynomial ring $S$. This gives the large odd degree range in four variables of the small tangent space conjecture. The argument does not specify the least threshold.

We use the notation and the deformation argument of the star configuration argument, Section 3. Those parts use only $n\ge 4$ and $s\ge 3$ apart from the proof of the rank lemma. We supply that lemma here with $m=s+2$, using a sparse set of marked triples. The randomness below selects a finite incidence pattern, independently of the coefficient field.

\subsection{A system on four indices}

Write $\bar T=[m]\setminus T$ and use concatenation for distinct indices forming a set. Put
\[
R_{ijk}=r_{\overline{ijk}},\qquad C_{i|jk}=c_{\overline{ijk},i}.
\]
We must show that for general $G\in S_{2m-5}^*$ the multiset relations $M(c)=N(r)$ force every $R$ to vanish and each row $C_{i|jk}$ to be constant in $jk$.

Each triple is either blank or marked at exactly one of its indices. Choose $G$ as the sum over $i$ of linear functionals factoring through the quotient by $l_i$. In the summand for $i$ prescribe the value on $l_{\bar i}f$ to be
\[
\sum_{jk: \,ijk\ \text{marked at }i} f(p_{\overline{ijk}}),
 \qquad f\in S_{m-4}.
\]
The sum uses unordered pairs. This prescription is possible because the points in that sum annihilate $l_i$ and multiplication by the image of $l_{\bar i}$ in the quotient ring is injective. Extend the resulting functional linearly. In particular $G$ kills products involving all $m$ labels. For $i\in Q$, $|Q|=4$, put
\[
g_i(Q)=G(l_{\bar i}l_{\bar Q}).
\]
Only the summand for $i$ contributes. Its contributing triples are exactly those in $Q$ marked at $i$, each with nonzero coefficient. We require nonvanishing only when there is exactly one such triple.

For a split of $Q$ into two pairs $X,Y$, set $A=\bar Y$, $B=\bar X$ and use the relation comparing $l_A l_B$ across the three splits. With $i'$ denoting the mate of $i$, the expression
\[
\sum_{i\in Q}g_i(Q) C'_{i|Q\setminus\{i,i'\}}
 -
 \sum_{h\notin Q}\ \sum_{x\in X,\ y\in Y}
 R_{xyh}\,g_x(X\cup\{y,h\})\,g_y(Y\cup\{x,h\})
 \tag{8.1}
\]
must be independent of the split, where
\[
C'_{i|jk}=C_{i|jk}-R_{ijk}\,G(l_{\overline{jk}}l_{\overline{ijk}}).
\]

Indeed the doubled indices in $\bar Q$ give zero in $M$ since removal of one occurrence still leaves every index. The single indices give the stated derivative sum before changing $C$ to $C'$. In $N$ the omitted triple $T$ of the evaluation must meet both $X$ and $Y$, or one product has full support. If $T\subset Q$, write $T=\{i\}\cup\{j,k\}$ with $jk$ a pair of the split. Its two factors evaluate to $g_i(Q)$ and $G(l_{\overline{jk}}l_{\overline{ijk}})$, giving the change of variables. Otherwise $T=xyh$ with exactly one index outside $Q$. The products $l_B l_{\bar T}$ and $l_A l_{\bar T}$ are respectively $l_{\bar x}l_{\overline{X\cup\{y,h\}}}$ and $l_{\bar y}l_{\overline{Y\cup\{x,h\}}}$. This proves (8.1).

\subsection{Sufficient properties of the marks}

Use the following three conditions.

\noindent\textit{Condition 1.} For each $i$ the graph on the remaining labels with edges $jk$ for triples $ijk$ marked at $i$ is connected.

\noindent\textit{Condition 2.} Given a set of at most four labels, one can adjoin a fresh label $a$ so that every triple through $a$ and two of the given labels is blank. One can also prescribe that exactly one specified such triple is marked at one specified index of it, keeping the rest blank.

\noindent\textit{Condition 3.} For every ordered triple $i,j,k$ which is blank or marked at $k$, there are distinct fresh $a,b$ with the following properties. Among the triples of $\{i,j,k,a,b\}$ other than $ijk$, exactly $ika$ and $jkb$ are marked, respectively at $i$ and $j$. For $Q=ijab$ and every $h$ outside these five labels, at most one triple consisting of $h$ and two members of $Q$ is marked.

To kill any given $R_{ijk}$, order its indices so that the third condition applies. All triples within $Q$ are blank, so the derivative sum vanishes. For $h$ outside the five labels, a nonzero product in (8.1) would need two distinct triples marked at $x$ and $y$, each involving $h$. For $h=k$ the only contributing centers can be $i,j$, since the possible mark at $k$ cannot be a center in $Q$. The pairs must be $ia,jb$ for both indicated marks to contribute. On that split the coefficient of $R_{ijk}$ is nonzero, and on the other two splits the sum is zero. Thus $R_{ijk}=0$.

Consequently $C'=C$. If $ijk$ is marked at $i$, adjoin $a$ making all triples involving $a$ blank within this four-set. The only nonzero coefficient is $g_i$, so
\[
C_{i|jk}=C_{i|ja}=C_{i|ka}.
\]
For two adjacent graph edges $jk,kl$ at $i$ we may use the same $a$ by condition 2 applied to $ijkl$. Thus condition 1 gives a common value on all edges in row $i$. If $ijk$ is blank, choose $a$ so that the only mark on $ijka$ is on $ika$ at $i$. Then $C_{i|jk}$ agrees with the edge value $C_{i|ka}$. Finally suppose $ijk$ is marked at $j$, renaming $j,k$ if needed. Again choose $a$ so the only additional mark is on $ika$ at $i$. In row $j$ the entries on $ik,ia,ka$ are already equal by the edge and blank cases. Thus the contribution from $j$ is constant across splits. The nonzero coefficient at $i$ again forces $C_{i|jk}=C_{i|ka}$.

\subsection{Existence of the pattern}

Mark each triple independently with probability $p=m^{-3/4}$, choosing the center uniformly. At a given $i$ each graph edge is present independently with probability $p/3$. The probability of disconnection is at most
\[
\sum_{1\le t\le (m-1)/2}\binom{m-1}{t}
 (1-p/3)^{t(m-1-t)}
 \le \exp(-\Omega(m^{1/4})),
\]
by summing a geometric majorant using $\binom{m-1}{t}\le m^t$. For each request in condition 2 the fresh labels are independent trials each succeeding with probability at least $(p/3)(1-p)^6$. Both conditions thus hold with probability tending to one by a union bound.

Fix $i,j,k$ and condition on the status of $ijk$. Expose all triples with exactly two members of this fixed set. In one half of the remaining labels seek candidates $a$ having only $ika$ marked among these exposed triples through $a$, with center $i$. In the other half seek $b$ analogously with only $jkb$ marked at $j$. Each success has probability $(p/3)(1-p)^2$. By binomial concentration, except with probability $\exp(-\Omega(m^{1/4}))$, each half gives at least $L=\lfloor m^{1/4}/20\rfloor$ candidates and at most $3m^{1/4}$ labels $h$ in total have $ijh$ marked. Pair the first $L$ successful labels of each half into $L$ disjoint candidate pairs.

For each candidate $(a,b)$ check that $iab,jab,kab$ are blank and check condition 3 for $h$ outside the fixed triple and \textbf{all} selected pairs. These checks, conditional on the exposure, are independent between candidates. Indeed any new triple examined must involve a label of the candidate and no label of another candidate. The probability of failure per candidate is bounded by
\[
3p+ 3m^{1/4}\cdot 5p + m\binom52 p^2 = O(m^{-1/2}).
\]
The first term checks the three blanks. For each $h$ the status of $ijh$ is known. If it is marked we require all five remaining triples blank, and otherwise at most one of them may be marked. Hence the probability that at least half the pairs fail is at most $2^L(O(m^{-1/2}))^{\lceil L/2\rceil}$.

It remains to check $h$ belonging to another selected pair. Here $ijh$ is blank by candidate selection. Among the still unexposed triples whose marks could spoil these checks there are at most $10L^2$ possibilities, each involving precisely two candidate pairs. Their expected number of marks is at most $10L^2p$. The probability that at least $\lceil L/5\rceil$ are marked is bounded by
\[
\binom{10L^2}{\lceil L/5\rceil}p^{\lceil L/5\rceil}
 \le (50eLp)^{\lceil L/5\rceil}.
\]
Outside this event fewer than $2L/5$ candidates can be spoiled, since each mark affects at most two candidates. Some candidate survives both stages. The bounds allow a union over all ordered triples. This proves existence for every sufficiently large $m$.

We have established the rank lemma on one specialization for each such $m$. The row constants always solve the equations with $R=0$, so maximal rank is open in the full space of $G$. In particular the additional nonvanishing conditions used to recover translations in Section 3.4 of the star argument can be imposed there. Its order-two argument and Section 3.5 now give the theorem. $\square$

\subsection{An explicit upper bound for the threshold}

We can make the argument effective and improve the scale of the estimates by increasing the density of marks. We use the same two exposures, but we only require a fixed small conditional probability of spoiling a candidate at each exposure. Put
\[
x=\sqrt m\ge10^5,\qquad p=\frac{1}{20x},
 \qquad L=\left\lfloor\frac{x}{400}\right\rfloor .
\]
Here $\log m=2\log x\le x/4000$, by checking the left endpoint and differentiating. In the connectivity sum, $m-1-t\ge m/3$. Hence for all rows together the failure probability is at most
\[
m\sum_{t\ge1}\exp(t\log m-tx/180)\le 2m e^{-x/200}.
\]
For the extension condition there are at most $100m^4$ requests. Indeed a set of at most four labels has at most six pairs and each new triple offers three choices of a center, in addition to the all-blank request. Each trial succeeds with probability at least $p/4$ and there are at least $m/2$ trials. This costs at most $100m^4 e^{-x/160}$.

For a fixed ordered triple each half has at least $2m/5$ labels and each label succeeds with probability at least $p/4$. The mean is at least $x/200$, and the probability of fewer than $L$ candidates is at most $e^{-x/1600}$ per half by the binomial lower tail. We can slightly sharpen this last estimate. Each half has at least $0.49m$ labels, and $(1-p)^2/3>0.32$. The mean is therefore at least $3x/400$. Since $L$ is at most one third of this mean, the bound $\exp(-\delta^2\mu/2)$ with $\delta=2/3$ and mean $\mu$ gives $e^{-x/600}$. This elementary tail estimate follows by applying Markov's inequality to $\exp(-tX)$ for a binomial variable $X$, taking $t=-\log(1-\delta)$ and using $\delta+(1-\delta)\log(1-\delta)\ge\delta^2/2$.

The count of marked $ijh$ has mean at most $x/20$, and the exponential moment at $\log 3$ bounds the probability of exceeding $3x/20$ by $(e/3)^{3x/20}$. The conditional failure probability per selected candidate in the first check is at most
\[
3p+(3x/20)\cdot5p+10mp^2
 =\frac{3}{20x}+\frac{25}{400}<\frac{1}{15}.
\]
Consequently the probability of losing half or more is at most $(2/\sqrt{15})^L$. For checks against other candidate pairs the base $50eLp$ is at most $e/160$. Since $L\ge x/402$, both probabilities are at most $e^{-x/620}$. Including the two half-samples and the count of marked triples, condition 3 costs at most $5m^3 e^{-x/620}$.

The sum of the three bounds is less than one, as follows by replacing $\log m$ with $x/4000$. This proves that $m=s+2\ge10^{10}$ suffices, uniformly over all characteristics. Only the choice of incidence pattern was probabilistic. Once it is made, the rank proof is over the original field or an extension used to ensure linear general position.

\subsection{The first seven conjectured degrees in four variables}

The asymptotic proof uses very sparse local constraints. Near the proposed threshold a different finite calculation is more efficient. We give an integer certificate for the initial interval. Its organization is important because full rank modulo even a long list of primes would leave the possibility of an exceptional characteristic.

\begin{theorem}\label{fourfinite}
In four variables the conclusion of Theorem~\ref{main} holds in every characteristic for $8\le s\le14$, that is, for odd degrees from $15$ through $27$.
\end{theorem}

\begin{proof}
Grade the four variables by a subset $W$ of $\mathbb Z/m$ where, locally in this proof, $m$ is a prime congruent to one modulo four. Let $t$ be the smaller positive square root of $-1$ modulo $m$ and put
\[
 W=\{1,t,-t,-1\}.
\]
These are the four elements of a multiplicative subgroup. Label variables by their weights and restrict $F$ to be supported on weight zero. The grading uses addition modulo $m$. It makes sense unchanged when $k$ has characteristic $m$. No roots of unity in $k$ occur in the argument.

For a residue $j$ let $W(r,j)$ denote the lexicographic list of weakly increasing length-$r$ words of weight $j$ in these four letters, represented throughout by least nonnegative residues. Write $A_j$ for the block of the middle contraction on weight $j$, with rows indexed by $W(s-1,-j)$ and columns by $W(s,j)$. The entry for two words is the value on their sorted concatenation. We will give integer examples with full row rank in all the blocks at once. For such an example let $K_j$ be the kernel of that block. The weight-$j$ part of $K^2$ is the sum of products $K_h K_l$ over unordered pairs with $h+l=j$ modulo $m$.

The desired product ranks in degree $2s$ are
\[
 |W(2s,j)|-\mathbf 1_{j\in W}.
\]
It suffices to prove these lower bounds for the least residue in each orbit under multiplication by $W$. Indeed permuting the variables by a multiplier sends the weight-zero family to itself and permutes all the product tests accordingly. Each successful rank test defines a nonempty open on the same irreducible family. Intersecting these opens imposes every test simultaneously.

For the reverse inequality, one nonzero translation in each weight from $W$ suffices. Such nonvanishing is again open, and can be verified just for weight one. Take a degree-$d$ word $v$ of weight zero avoiding the variable of weight one, and prescribe its coefficient to be one. The translation in that direction takes value one on the product of $v$ with the weight-one variable. The three respective moduli $5,13,29$ allow the following starting multisets for $v$, with negative residues written as negative integers.
\[
 (-1)^5,\qquad (-5)^2(-1)^3,\qquad
 (-12)^2(-1)^5 .
\]
Here exponents denote multiplicities, not exponentiation of residues. Their sums are $-5,-13,-29$. Adjoin pairs of weights $t,-t$ to reach the desired odd length. This proves that all four translations can be independent within the weight-zero family.

It remains to verify the lower bounds. For the data in the following table, use the recurrence of Section 7.6 starting at a seed $x$, assigning successive residues modulo five minus two in the order $W(2s-1,0)$. All other coefficients are zero. The parameter $p$ below is an auxiliary prime for choosing minors. Every determinant entering the final test is taken over the integers.

For each block $A_j$ choose the lexicographically first independent columns modulo $p$, proceeding in the word order and keeping a column exactly when it increases rank. They give a square matrix $B_j$ of determinant $\delta_j$. Using the adjugate formula of Section 7.6 construct an ordered kernel basis with a coefficient $\delta_j$ at each new free position. For each representative weight form the product table $T$ with one product per row and columns indexed by the words of degree $2s$ in that weight. Order pairs of weights by smaller residue first and within each pair use lexicographic order of the two free positions, retaining weakly increasing pairs when the weights agree.

Select the first independent rows and first independent columns of $T$ modulo $p$, independently. The intersection gives a square submatrix of full rank modulo $p$. Indeed the selected columns span the entire column space and restricting that space to the selected rows is injective. Let $H$ be the absolute product of all $\delta_j$ and the integer determinants of these selected submatrices, one for each representative weight. Whenever $H$ is a unit in the coefficient field, all kernel bases and all lower bounds used in constructing $H$ therefore survive.

Use successive primes in the list $2,3,5,7,11,13,17,29$, truncating after $N$ entries. For the first prime use the displayed seed $x$. For the others use $10j+1$ where $j$ starts at zero for the first prime, except that $s=8$ uses seed one throughout. The last column lists the bit lengths of the successive running greatest common divisors of $H$. Bit length one means the positive integer one.
\[
\begin{array}{c|rrr|l}
 s&m&x&N&\text{bit lengths}\\\hline
 8&5&1&3&38843,454,1\\
 9&13&1&5&16620,1163,125,4,1\\
 10&13&3&6&32014,1102,170,6,6,1\\
 11&13&1&5&64592,464,460,460,1\\
 12&29&73&7&35019,2923,1359,935,693,5,1\\
 13&29&6&7&57415,2322,914,459,27,5,1\\
 14&29&8&8&96128,4532,1917,1425,327,320,5,1
\end{array}
\]
The calculation is reproduced below. For example at $s=8$ the five middle blocks each have $24$ rows and $33$ columns. There are two product tests. Their tables have $207$ rows each, with $193$ and $194$ columns, and the ranks sought are both $193$. This is much smaller than the single ungraded product table with $1035$ rows and $969$ columns.

For each $s$ no prime can divide all the products $H$. Thus every characteristic has the asserted lower bounds. By the open intersections above this proves the degree-$2s$ claim on the weight-zero family. Passing to the full space of forms, we intersect again with the open condition in Section 3.5. This last step uses the full space, since the form used for the prolongation test need not be a weight-zero form. It proves the stated next-degree assertion.
\end{proof}

\subsection{Reproducing the integer calculation}

The following Python verifier uses the integer and prime-field matrices of \texttt{python-flint} 0.9.0 \cite{flint}. All residue-field operations choose indices for the minors. The inverse in the kernel construction is rational, and the assertions check its cleared columns exactly. The final assertion checks that the running greatest common divisor reaches one. A residue modulo $1000000007$ is printed as an additional check. One can instead use the fraction-free recurrence of Section 7.6 to evaluate the same determinants.

{\footnotesize
\begin{verbatim}
from itertools import combinations_with_replacement as rep
from math import gcd, prod
from flint import fmpz_mat as Z, nmod_mat as Fp

def piv(A,p):
    B,r = Fp(A,p).rref()
    return [next(j for j in range(B.ncols()) if B[i,j])
            for i in range(r)]

def test(s,m,p,x):
    t = next(a for a in range(m) if a*a%m == m-1)
    W = sorted([1,t,m-t,m-1])
    def words(n,j):
        return [v for v in rep(W,n) if sum(v)%m == j%m]
    def mul(v,w):
        return tuple(sorted(v+w))
    f = {}
    for v in words(2*s-1,0):
        x = x*16807 % 2147483647
        f[v] = x%5-2
    K = []
    H = 1
    for j in range(m):
        U = words(s,j)
        A = [[f[mul(a,b)] for b in U]
             for a in words(s-1,-j)]
        L = piv(A,p)
        assert len(L) == len(A)
        B = Z([[r[i] for i in L] for r in A])
        d = int(B.det())
        H *= d
        N = -B.inv()*Z(A)*d
        assert B*N == -Z(A)*d
        G = []
        for i in range(len(U)):
            if i not in L:
                q = {U[i]:d}
                for h,l in enumerate(L):
                    q[U[l]] = int(N[h,i])
                    assert q[U[l]] == N[h,i]
                G.append(q)
        K.append(G)
    for j in sorted({min(a*i%m for a in W)
                     for i in range(m)}):
        E = words(2*s,j)
        T = []
        for h in range(m):
            k = (j-h)%m
            if k < h:
                continue
            for i,a in enumerate(K[h]):
                start = i if h == k else 0
                for b in K[k][start:]:
                    row = dict.fromkeys(E,0)
                    for v,c in a.items():
                        for w,d in b.items():
                            row[mul(v,w)] += c*d
                    T.append(list(row.values()))
        A = [[x%p for x in r] for r in T]
        C = piv(A,p)
        R = piv(list(map(list,zip(*A))),p)
        assert len(C) == len(E)-(j == 1)
        M = Z([[T[i][l] for l in C] for i in R])
        H *= int(M.det())
    assert H%p
    return abs(H)

for s,m,x,n in [(8,5,1,3),(9,13,1,5),(10,13,3,6),
                (11,13,1,5),(12,29,73,7),(13,29,6,7),
                (14,29,8,8)]:
    g = 0
    for j,p in enumerate([2,3,5,7,11,13,17,29][:n]):
        seed = x if j == 0 or s == 8 else 10*j+1
        g = gcd(g,test(s,m,p,seed))
        print(s,p,g.bit_length(),g%1000000007,flush=True)
    assert g == 1
\end{verbatim}
}

\section[The cubic case]{The cubic small tangent space condition in every characteristic}

Let $U$ be an $n$-dimensional vector space and $S=\operatorname{Sym} U$. A cubic here is a functional $F$ on $S_3$, equivalently a symmetric trilinear form. In coordinates we list monomials with their values under $F$. Thus $ax^2$ with coefficient one means $F(a,x,x)=1$, with no factorial. Let $I_F$ denote the apolar ideal, whose degree $i$ part is the kernel of the pairing with $S_{3-i}$, taking the whole space for $i>3$.

\textbf{Theorem.} Over any algebraically closed field, for $n=6$ or $n\ge8$, a general cubic has apolar Hilbert function $(1,n,n,1)$ and
\[
\operatorname{Hilb}_{S/I_F^2}
   =\left(1,n,\binom{n+1}2,\binom{n+2}3,n\right).
\]
Here general means a nonempty Zariski open condition. Over a finite field this need not supply a rational point of the open set. In dimension nine we give a single zero-one example that works over every field.

This concerns the cubic case of the Iarrobino--Kanev small tangent space conjecture in Szafarczyk \cite{Sz}. That paper proves the result in all characteristics for $n\ge18$ and treats the smaller dimensions in characteristics zero, two and three. We give a uniform two-variable induction with small initial cases. 

\subsection{What to check}

Write $K_F=\ker(S_2\to U^*)$ for the quadratic kernel. We work with concise forms, meaning that this map is onto, or equivalently $I_F$ has no linear part. It is enough to show
\[
\dim S_4/K_F^2\le n,\qquad S_5=S_1 K_F^2,
 \tag{9.1}
\]
where the square denotes the span of products. Indeed every $\ell\in U^*$ gives a functional on quartics
\[
D_\ell F(u_1u_2u_3u_4)=
 \sum_i\ell(u_i)F\left(\prod_{j\ne i}u_j\right).
\]
It annihilates $K_F^2$ by the product rule. In the examples below these $n$ functionals are independent. Independence, concision and (9.1) are open conditions by minors, since on a chart of full rank the quadratic kernel has a basis varying regularly. Call the conjunction of these conditions good. The Hilbert function follows immediately, including vanishing in every degree above four.

\subsection{The operation adding two variables}

Fix $n\ge6$. Let $Z$ have basis $x,y$ and choose a surjection $M:U\to\operatorname{SymBil}(Z)$ onto the symmetric bilinear forms, with kernel $W$. Denote the matrix at $u$ by $M_u$. On $U\oplus Z$ form the cubic
\[
\begin{gathered}
G|_{U^3}=F,\qquad G(u,z,z')=M_u(z,z'),\\
G(U,U,Z)=G(Z,Z,Z)=0.
\end{gathered}
\]
This is concise when $F$ is. We will need two generic properties of $F$ for this fixed $M$.

\noindent\(\bullet\) The map $\operatorname{Sym}^2 W\to U^*$ given by $F$ is onto.

\noindent\(\bullet\) Suppose $H$ is a $Z^*$-valued symmetric trilinear form on $U$. Assume that for every $R\in K_F$ there exists $z_R\in Z$ with
\[
H(R,u)=M_u z_R\quad(u\in U).
                     \tag{9.2}
\]
Then $H=\ell F$ for some $\ell\in Z^*$.

Here and below a matrix maps $Z$ to $Z^*$. We prove both generic properties in Section 9.3.

\textbf{Extension lemma.} If good cubics exist in dimension $n$, they exist in dimension $n+2$.

\textbf{Proof.} By irreducibility take a good $F$ satisfying the two generic properties. For a quartic functional $B$ vanishing on $K_G^2$, its restriction to old variables annihilates $K_F^2$ since $K_F\subset K_G$. Subtract $D_\ell G$ for a functional on $U$ extended by zero, so that the restriction is zero.

Group evaluations of $B$ by their number of arguments in $Z$. With one new argument they give $H$ of (9.2). Indeed the mixed quadratic kernel is the kernel of $U\otimes Z\to Z^*$ sending $uz$ to $M_u z$. Pairing it with $R\in K_F$ gives exactly (9.2) by duality. Subtract a translation with $\ell$ supported on $Z$ to kill this part as well.

For $z,z'\in Z$ choose $q\in\operatorname{Sym}^2 W$ representing $u\mapsto M_u(z,z')$ under $F$. Then $zz'-q\in K_G$. With two new arguments, $B(zz',R)=B(q,R)=0$ for $R\in K_F$. Also $B(zz',ww')=0$ for $w,w'\in W$ because $zw,z'w'$ are in $K_G$. The first generic property now kills the whole two-argument part.

With three new arguments, pairing $zz'-q$ with the mixed kernel shows
\[
B(z,z',z'',u)= (M_u A(z,z'))(z'')
\]
for a symmetric bilinear $Z$-valued map $A$. For fixed $z$, symmetry in $z',z''$ says that $M A(z,-)$ is a symmetric matrix for every symmetric matrix $M$. Testing the two coordinate projections and the swap matrix forces $A(z,-)$ to be scalar. Symmetry in $z,z'$ then forces zero since $\dim Z=2$. With four new arguments use a product of two relations $zz'-q$. All other terms have already vanished.

The translations are independent by restriction first to $U^4$ and then to $U^3 Z$. Finally let a quintic functional $P$ vanish on $(U\oplus Z)K_G^2$. Every first contraction $P_v$ is a translation. The restriction to $U^5$ vanishes by (9.1) for $F$. Thus for $u\in U$, $P_u$ is a translation supported on $Z$. Fix $z\in Z$. Then $P(z,u,v,w,t)=l_z(u)F(v,w,t)$ on old variables, with $l_z$ linear. Symmetry implies $l_z=0$, since otherwise every $u\in\ker l_z$ contracts $F$ to zero. Hence $P_u=0$ for every old $u$. Now $P_z$ vanishes on $U^4$ and $U^3Z$, which detect all translations. This proves (9.1). $\square$

\subsection{Why the two generic properties hold}

Here no goodness assumption is made. The properties are open on the concise locus. In (9.2) one takes the map from $H$ to the restrictions on $K_F\otimes\ker(U\otimes Z\to Z^*)$. Its kernel always contains $Z^* F$. It suffices to exhibit one example attaining dimension two.

First suppose $n=6$. Give $W$ basis $w_1,w_2,w_3$ and take lifts $v_1,v_2,v_3$ of the two diagonal units and the swap matrix, in that order. Use the cubic with values one on
\[
w_i^3,\quad v_i^3,\quad v_iw_jw_k\quad(\{i,j,k\}=\{1,2,3\})
\]
and zero elsewhere. The six pairs in $W$ give the six dual basis vectors. For each scalar component $H_0$ of $H$, (9.2) implies
\[
H_0(w,u,u')=F(Aw,u,u')\quad(w\in W)
\]
for a linear map $A:W\to U$, by annihilation of $K_F$ and concision. Write $Aw_i=\sum_l(a_{li}w_l+b_{li}v_l)$.

For distinct $i,j,k$, compare the two orders of $w_i,w_j$ with third argument $v_i$. This gives $a_{ki}=0$. With third argument $v_k$ we get $a_{ii}=a_{jj}$. On $w_i,w_j,w_j$ symmetry gives $a_{ji}=b_{kj}$, so the off-diagonal entries of $b$ vanish too. On $w_1,w_2,w_3$ all diagonal entries of $b$ agree. Subtract a multiple of $F$ in each component. We have reduced to $Aw_i=b_0v_i$ componentwise.

The pair $w_1 v_1$ belongs to $K_F$. Its evaluations under $H$ on $v_1,v_2,v_3$ are respectively the vector of remaining coefficients $b_0$, zero and zero. By (9.2) the invertibility of $M_{v_3}$ forces all three evaluations to vanish. Thus $H$ vanishes whenever one slot lies in $W$.

For arbitrary $u,v\in U$ replace $uv$ by a pair combination from $\operatorname{Sym}^2 W$ with the same image under $F$. Equation (9.2) now says $H(u,v,t)=M_t z(u,v)$ for a bilinear $z$. For fixed $u$ choose $e$ with $M_e=1$ (the identity matrix). Symmetry gives $z(u,v)=M_v z(u,e)$ in coordinates. Hence every commutator $M_tM_v-M_vM_t$ kills $z(u,e)$. The commutator of the first diagonal unit and the swap matrix is invertible even in characteristic two. This finishes the base case.

For the induction enlarge $W$ and $U$ by one vector $r$, with $M_r=0$. Use $F_0=F+r^3$ and deform to $F_s$ by setting
\[
F_s(r,u,v)=s B(u,v)\quad(u,v\in U)
\]
while leaving all other entries fixed. Choose the symmetric form $B$ so its restriction to $W\times U$ is outside the space of restrictions of $F(a,-,-)$ for $a\in U$. Such a choice exists since the restrictions of symmetric forms have dimension $\binom{n+1}2-6>n$. Surjectivity from pairs in the enlarged kernel of $M$ holds already at $s=0$.

At $s=0$, (9.2) restricts on $U$ to the old condition, so each scalar component on $U$ is $\lambda F$. The representation by $A$ on the enlarged kernel gives $Aw=\lambda w$ modulo $r$ for $w\in W$. Symmetry on $r,w,v$ for $v\in U$ gives $F((Ar)_U,w,v)=0$, hence $(Ar)_U=0$ by surjectivity from $W$ pairs. Symmetry on $w,r,r$ then removes the $r$ part of $Aw$. Write $Ar=\mu r$.

If there were extra solutions over the Laurent series field, subtract multiples of $F_s$ to set both components to zero on a fixed old triple of nonzero $F$ value. Multiply by a power of $s$ to get integral series with nonzero reduction. All kernel conditions specialize since the contraction map has a unit maximal minor. The representations $A_s$ are integral series as well by that same minor. At zero we have $\lambda=0$ in both components. Compare coefficients of $s$ in
\[
F_s(A_s w,r,v)=F_s(A_s r,w,v).
\]
Writing $A_s=A+s A_1+\cdots$ gives $0=\mu B(w,v)+F((A_1r)_U,w,v)$. By choice of $B$, $\mu=0$. All tuples involving $r$ are controlled by $Ar$ and the old tuples by $\lambda F$. The entire reduction therefore vanishes, a contradiction. A nonzero minor over the Laurent series field is a nonzero polynomial after clearing chart denominators, so the generic condition follows over the original algebraically closed field. This proves both properties for every $n\ge6$.

\subsection{Six variables}

Use pairs $(a,x),(b,y),(c,z)$ and take
\[
abc+ax^2+by^2+cz^2+txyz,\qquad t\ne0,\quad t^2\ne1.
\]
All simultaneous permutations of the pairs are allowed. The quadratic kernel is spanned by the permutations of
\[
a^2,\quad ay,\quad x^2-bc,\quad yz-t ax.
\]
This follows immediately by contraction, which is onto. All reductions below are modulo \textbf{products} of two kernel elements. A quadratic relation can be used when multiplied by another kernel element.

Grade by $(\mathbb Z/2)^2$, giving $x,y,z$ the three distinct nonzero grades and the other variables grade zero. We reduce grade zero and the grade of $x$.

\textbf{Grade zero.} The quartics in $a,b,c$ reduce to permutations of $a^2bc$. Indeed $a^4,a^2b^2$ vanish and $a^3c=a^2 y^2=0$. Among the terms with $x^2$ and two old letters only $a^2x^2=a^2bc$, $abx^2$ and $acx^2$ need be retained since both $bx,cx$ are in the kernel. Also
\[
\begin{gathered}
x^4=0,\quad cxyz=t acx^2=t bcy^2,\\
x^2y^2=acx^2+bcy^2-abc^2=2t cxyz-t^2 c^2z^2 .
\end{gathered}
\]
Use successively $(x^2-bc)^2$, the products of $cx,cy$ with $yz-t ax,xz-t by$ respectively, then $(x^2-bc)(y^2-ac)$ and $(xy-t cz)^2$. Since $c^2z^2=abc^2$ and $1-t^2\ne0$, we get $abc^2=2cxyz/t$. Hence only $axyz,bxyz,cxyz$ are needed.

\textbf{Grade of $x$.} With three old letters and $x$ only $a^3x,ab^2x,ac^2x,abcx$ can survive by the monomial relations. With two old letters and $yz$ only $b^2yz,c^2yz$ can survive. Multiplying $yz-t ax$ by each old square gives $a^3x=0$ and $c^2yz=t ac^2x$ with the corresponding $b$ identity. Next
\[
cxy^2=ac^2x=t c^2yz=t^2 ac^2x ,
\]
where $cx(y^2-ac)$ and $cy(xy-t cz)$ give the first two comparisons. Thus $ac^2x=0$ and likewise $ab^2x=0$.

The remaining mixed terms satisfy
\[
bx^3=cx^3=0,\quad bxy^2=cxz^2=abcx,\quad
 axy^2=axz^2=0 .
\]
Use $bx,cx$ times the square relations and $ay(xy-t cz)$ with its permutation. Finally $y^3z=yz^3=0$ by $(y^2-ac)(yz-t ax)$ and its permutation, and
\[
x^2yz=t ax^3-t abcx=2t abcx
\]
by $(x^2-bc)(yz-t ax)$ and $(xz-t by)(xy-t cz)$. This leaves only $abcx$ in this grade.

We have six representatives, each a different variable times one of the two triples $abc,xyz$ in which it does not occur. They pair diagonally and nontrivially with the six translations. Every representative times any variable vanishes. For $abcx$, the old letters use $a^2bx=ab^2x=ac^2x=0$, and the new ones use $bcx^2=acxy=abxz=0$. For $axyz$, the old letters use $a^2yz=abyz=acyz=0$, while multiplication by $y,z$ uses $axy^2=axz^2=0$. For multiplication by $x$ write $axyz=t aby^2$ and use $axy^2=0$. This proves (9.1).

\subsection{Nine variables}

Place nine variables in a three by three array. Take the six row and column triples as monomials of the cubic, all with value one. Call two occurrences adjacent when their cells are distinct and in a common row or column. Nonadjacent pairs, including squares, are in the quadratic kernel. The two complementary pairs to any cell in its row and column have equal contraction, the corresponding dual basis vector, so their difference also lies in the kernel. This proves concision.

A quartic with two disjoint nonadjacent pairs of occurrences vanishes modulo $K_F^2$. Otherwise the graph of nonadjacent pairs on the four positions is intersecting, hence contained in a star or a triangle. Therefore the adjacency graph contains a triangle or a star on all four positions. A triangle is a row or column triple. In the star case without a triangle, among the three neighbors of the center $a$ at least two are in the same direction. They must coincide, say at $b$, since otherwise there is a triangle. Write the word as $abbd$. The pair $bd$ is nonadjacent. Replace $ab$ by the complementary pair $xy$ in the perpendicular line through the third cell of the line $ab$, using the kernel factor $bd$. Both $x,y$ are nonadjacent to $b$ and at least one is nonadjacent to $d$ (which is either $b$ or on the perpendicular through $a$). Thus $xybd=0$.

For fixed $d$, the four triples avoiding $d$, multiplied by $d$, all agree. Any avoiding row meets any avoiding column at a cell $e$ nonadjacent to $d$, so use the difference of the complementary pairs times $ed$. Denote the common class by $E_d$. For a triple $abc$ the relation
\[
(ac-xy)(bc-zw)=0
\]
uses the perpendicular pairs at $b,a$ respectively. The word $xyzw$ vanishes by pairing opposite corners of the resulting rectangle. Each cross term represents $E_c$. Thus $abc^2=2E_c$. The nine classes $E_d$ span and pair as the identity with translations. To kill $E_d e$ choose a row avoiding both $d$ and $e$. Each of the two cells has at least two nonneighbors on that row. Choose different ones and use the two kernel pairs. This proves (9.1) over every field.

The six-variable and nine-variable cases with the extension lemma cover exactly the dimensions claimed. $\square$

\section[Zero-one forms in high dimension]{The odd-degree small tangent space condition above a polynomial dimension threshold}

\textbf{Theorem.} Let $t\ge2$, $s=t+1$ and $n\ge(256t)^8$. In every characteristic the general divided-power form $F$ of degree $d=2t+1$ in $n$ variables is compressed and its apolar ideal $I_F$ in the polynomial ring $S$ satisfies
\[
\dim(S/I_F^2)_j=
 \begin{cases}
 \binom{n+j-1}{j},&0\le j\le 2t+1,\\
 n,&j=2t+2,\\
 0,&j\ge2t+3.
 \end{cases}
\]
Here general refers to a nonempty Zariski open set over the algebraic closure. A single example with coefficients zero and one works over all fields. The conjecture in question is the odd-degree small tangent space condition discussed in Szafarczyk \cite{Sz}. This theorem treats the indicated dimension range.

The key is to allow a monomial of degree $s$ to have several partners under contraction. Its image can be represented by a \textbf{sum} of monomials with unique partners. Each replacement can be chosen to work against a small prescribed list of other monomials. This avoids requiring all the degree-$s$ submonomials of a large support to be unique at once.

\subsection{Local conditions on a family of blocks}

A word is a multiset of letters from $[n]$, identified with a monomial in $S$. Juxtaposition adds multisets, and division removes occurrences. A block is a word of length $d$. Given a family $\mathcal B$ of distinct blocks, define for each word $A$ of length $s$
\[
\mathcal P(A)=\{P:|P|=t,\ AP\in\mathcal B\}.
\]
A word of length $s$ is bad if this set is empty and clean if the set is a singleton. A block $E$ is safe for $e$ if it avoids $e$ and the only block dividing $Ee$ is $E$. Write $L=32t$.

We will use three conditions.

\noindent\textit{Condition 1.} Every word of length $s$ has at most $L$ partners.

\noindent\textit{Condition 2.} Given a word $P$ of length $t$, a set $D$ of at most $4Ls$ letters containing its support, a list of at most $L+1$ words $B$ of length $s$ supported on $D$ with $P\nmid B$, and a designated $b\in D$ for each $B$ whose multiplicity is larger in $B$ than in $P$, one can choose a squarefree $X$ of length $s$ avoiding $D$ and a letter $a\in X$ such that

\noindent\(\bullet\) $\mathcal P(X)=\{P\}$,

\noindent\(\bullet\) for each listed pair $(B,b)$, $(B/b)a$ is bad, and $(X/a)b$ is bad if $b\nmid P$, or clean with partner $(P/b)a$ otherwise.

   One may additionally prescribe one letter $f$ in $D$ outside $P$ and require $(X/a)f$ to be bad. The list can be empty.

\noindent\textit{Condition 3.} For every $e$, the squarefree blocks safe for $e$ cover all squarefree words of length $t$ avoiding $e$, and are connected by steps sharing a length-$t$ word.

The proof of existence occupies Sections 10.4--10.5. Define $F$ as the linear functional on $S_d$ equal to one on the blocks and zero elsewhere. The map $S_s\to S_t^*$ sends $A$ to the sum of the dual vectors for $\mathcal P(A)$. Condition 2 supplies every dual basis vector. By transposition the degree-$t$ contraction is injective, and so are all lower contractions by multiplying to degree $t$. This proves compression. Let $K=(I_F)_s$ be the kernel in degree $s$. Write $\equiv$ for equality in $S_{2s}$ modulo the span of products $K^2$. Whenever $A-A',B-B'\in K$ we have
\[
AB\equiv A'B+AB'-A'B'. \tag{10.1}
\]
A replacement with only one factor changes no class if the other factor belongs to $K$.

\subsection{Simultaneous exchanges}

\textbf{Exchange.} Every listed $B$ in condition 2 satisfies $XB\equiv0$ for the chosen $X$. Indeed
\[
XB=((X/a)b)((B/b)a).
\]
The second factor is bad. If $b$ is absent from $P$ the first is bad too. Otherwise the first is clean with partner $P'=(P/b)a$. This partner does not divide $B'=(B/b)a$ since $P$ does not divide $B$. The multiplicity excess of $b$ persists. Replace the first factor by a completion from condition 2 for $P'$ with the single test $(B',b)$. This is valid since $B'$ is bad. The multiplicity of $b$ in the partner has decreased by one. Induction gives the exchange.

For an arbitrary word $AB$ with $|A|=|B|=s$, replace $A$ and $B$ in (10.1) by
\[
A'=\sum_{P\in\mathcal P(A)}X_P,\qquad
 B'=\sum_{Q\in\mathcal P(B)}Y_Q.
\]
Choose each $X_P$ by condition 2 avoiding $A,B,P$ and the supports of all partners of $B$. If $P\nmid B$, list $B$ for the exchange. Then choose $Y_Q$ avoiding $A,B,Q$, all the $X_P$, and all partners of $A$. List every $X_P$ and, if $Q\nmid A$, also $A$. Here $Q\nmid X_P$ because $X_P$ avoids $Q$. The list has at most $L+1$ entries. All forbidden sets have size at most $(2L+3)s\le4Ls$.

All the cross terms vanish by exchange. Thus
\[
AB\equiv
 \sum_{\substack{P\in\mathcal P(A)\\P\mid B}} X_P B
 +
 \sum_{\substack{Q\in\mathcal P(B)\\Q\mid A}} A Y_Q.
 \tag{10.2}
\]

In either sum a surviving term has the form $XPe$ for a letter $e$, where $X$ is a clean completion of $P$, avoids $P,e$, and avoids the supports of all partners of $Pe$. The only block dividing $XPe$ is $XP$. Removing a letter of $Pe$ to get a block must leave partner $P$ since $X$ is clean. Removing a letter of $X$ would give a partner of $Pe$ supported in $X$, impossible. Call such a completion suitable for $(P,e)$. The number of letters to avoid to obtain it by condition 2 is at most $(L+1)s$. In particular a word of length $2s$ with no block divisor vanishes by (10.2).

\subsection{Identifying the surviving classes}

For safe blocks $E$ avoiding $e$, all $Ee$ represent the same class $V_e$. To see this first take two safe blocks sharing $P$ of length $t$. Write $E=AP$ and use (10.2) with $B=Pe$. In the first sum the only term comes from $P$ because $E$ is safe. In the second sum any term would give a block containing $e$, which is impossible. Thus $Ee\equiv X_P Pe$. We can choose the same $X_P$ at the two ends of the step by avoiding both old halves $A$, since $P$ needs no exchange test. The forbidden set still has size at most $(L+4)s$.

Condition 3 connects the safe squarefree blocks. An arbitrary safe block containing a length-$t$ word $P$ shares $P$ with a block $PX$ for a suitable squarefree completion avoiding $e$. The latter block is safe by the observation after (10.2), and contains a squarefree length-$t$ word inside $X$. This connects it to a safe squarefree block by condition 3. This proves the assertion for all safe blocks.

Suppose $W$ has length $2s$ with exactly one block divisor $W/e$. If $e$ occurs $h$ times in $W$, then
\[
W\equiv h V_e .
\]
For $h=1$ this is precisely safety. For $h>1$ split $W=AB$ with $e$ present in both factors. In (10.2) the only terms are for $P=B/e$ and $Q=A/e$. Both resulting words have just one block divisor, with missing letter $e$. Their multiplicities of $e$ are its multiplicities in $B$ and $A$ respectively. Induction proves the formula, including in positive characteristic. Applying (10.2) once more shows that \textbf{all} classes lie in the span of the $V_e$, even for words with several block divisors.

The functionals $f\mapsto F(\partial f/\partial e)$ annihilate $K^2$ by the product rule. They pair with the $V_e$ as the identity matrix, since a safe representative has just one block divisor and the added letter occurs once. Thus the dimension is exactly $n$.

For two letters $e,f$ choose any $P_0$ of length $t$ avoiding them. Apply condition 2 with $e,f$ forbidden and extra test letter $e$. Taking $P=X/a$ gives a squarefree word with $Pe$ bad. Next choose a suitable completion $Y$ for $(P,e)$ avoiding $f$ and with extra test letter $f$. Thus $(Y/b)f$ is bad for some $b\in Y$. Now $PY$ is safe for $e$ and $PYef$ contains the disjoint bad factors $Pe$ and $(Y/b)f$. Therefore $V_e f=0$ modulo the degree-$2s+1$ part of $I_F^2$. This works also when $f=e$. All higher degrees vanish as well. Full contraction rank in the middle degree, the product spans and independence of the derivative functionals are open rank conditions on a chart where the contraction has full rank. This proves the generic conclusion once the block family is constructed.

\subsection{Simultaneous local choices in a random support}

Set $\lambda=n^{3/8}$ and retain each multiset of size $d$ independently with probability $p=s!\lambda/n^s$. We assume $n\ge(256t)^8$. In particular $p<1$. The expected number of blocks through a fixed word of length $s$ is
\[
p\binom{n+t-1}{t}\le 2s\lambda/n\le n^{-1/2}.
\]
Here the rising factorial correction is bounded by $\exp(t^2/n)<2$. By counting lists of distinct blocks, failure of condition 1 has probability at most $n^{s-L/2}$.

For each $P$ of length $t$ the candidate blocks are $PX$ with $X$ squarefree of size $s$ outside the support of $P$. Their expected number selected is between $\lambda/2$ and $\lambda$ since $\binom{n-t}s\ge n^s/(2s!)$. The binomial lower tail gives probability at most $\exp(-\lambda/16)$ of fewer than $M=\lfloor\lambda/4\rfloor$ selections. Conditional on at least $M$, the first $M$ in uniform random order form a sample without replacement from the candidates. Greedily keep disjoint $X$'s. At each step the conditional probability of an intersection with previously kept words is at most $2Ms^2/(n-t)\le n^{-1/4}$, by the union bound and because removing at most $M$ candidates loses less than half the population. The probability of at least $M/2$ rejections is at most $2^M n^{-M/8}$. Thus except with probability
\[
n^t(\exp(-\lambda/16)+2^M n^{-M/8})
\]
every $P$ has a collection of at least $\lambda/10$ selected completions with pairwise disjoint $X$.

Fix the least letter of $X$ as $a$. Consider separately each of the following tests for a fixed $P$.

\noindent\(\bullet\) Require $X$ clean.

\noindent\(\bullet\) Fix $B,b$ as in condition 2 and consider only candidates disjoint from $B$ in the $X$ part. Require the two assertions for $(B,b)$.

\noindent\(\bullet\) Fix $f$ outside $P$ and consider only $X$ avoiding $f$. Require $(X/a)f$ bad.

For a candidate, failure of a relevant test requires a \textbf{different} selected block containing one of at most two specified words of length $s$. Indeed $(B/b)a$ cannot divide $PX$ because $B/b\ne P$ and $B$ avoids $X$. The word $(X/a)b$ divides $PX$ exactly when $b\mid P$, and then its partner there is $(P/b)a$. Every tested word uses a letter of $X$.

For one fixed test count ordered pairs consisting of a selected candidate and a different selected block spoiling it. Their expected number is bounded by
\[
\lambda\cdot 4s\lambda/n\le n^{-1/8}.
\]
The probability of $L$ such pairs with all $2L$ blocks distinct is at most $n^{-L/8}$ by independence, summing products over ordered lists. There are at most $n^{2t+3}$ tests including choices of $P$. Outside an event of probability at most $n^{2t+3-L/8}$ each test has a maximal matching with fewer than $L$ pairs. Its endpoints meet every offending pair.

In any collection of disjoint $X$ as above, each endpoint accounts for at most one candidate as first member and at most $d$ spoiled candidates as second member, since it must meet their disjoint $X$'s. Thus each test eliminates at most $2L(d+1)$ candidates. Avoiding $D$ costs at most $4Ls$ candidates by disjointness. The total number lost for any requested list, including cleanliness and the extra test, is at most
\[
4Ls+(L+3)2L(d+1)<\lambda/10 .
\]
This gives condition 2 for all lists at once. In particular no independence between adaptively chosen tests is needed.

\subsection{Connectivity after unsafe blocks are removed}

Fix $e$. A squarefree block $E$ avoiding $e$ is unsafe precisely when a block $E'=Ee/x$ is selected for some $x\in E$. The expected number of such ordered pairs of selected blocks is at most
\[
\frac{dn^d}{d!}p^2=\frac{d(s!)^2}{d!}n^{-1/4}\le n^{-1/8}.
\]
Here $(s!)^2\le d!$ for $t\ge2$. As before the probability of a matching of size $L$ for some $e$ is at most $n^{1-L/8}$. Each second member has at most $n$ potential first members, with $np\le n^{-t/2}$ by $s!\le n^{s/8}$. The probability any second member for any $e$ has eight or more selected predecessors is at most $n^{d+1-4t}$. In the absence of these events there are at most $J=9L$ unsafe selected squarefree blocks avoiding $e$. Indeed a maximal matching covers all pairs by its endpoints, and for this fixed $e$ the first and second vertex classes are disjoint.

We prove that the selected squarefree blocks avoiding $e$ remain connected on the squarefree $t$-sets even after arbitrary deletion of $J$ blocks. Write
\[
\begin{gathered}
N=\binom{n-1}t,\qquad D=\binom{n-1}d,\qquad q=\binom dt,\\
R=\binom{n-1-t}s .
\end{gathered}
\]
Thus $Dq=NR$ and $pR\ge\lambda/2$. A block joins all the $q$ vertices contained in it, with the $N$ vertices being the $t$-sets avoiding $e$.

For a block $E$, let $L_E$ be the orthogonal projection on real functions on the $N$ vertices that subtracts the mean on the $q$ vertices of $E$ and sets all other coordinates to zero. For uniformly random $E$ and every mean-zero $g$ we have
\[
\mathbb E \|L_Eg\|^2\ge\frac{q}{4N}\|g\|^2.
 \tag{10.3}
\]
To see this, given $E$ choose two uniformly random ordered disjoint $t$-subsets $A,B$ of $E$. Both marginals are uniform there. The conditional mean of $(g(A)-g(B))^2$ is at most four times the variance on $E$ by subtracting the mean. Unconditionally this gives a uniform ordered disjoint pair in the whole ground set avoiding $e$. For two independent uniform vertices the expected square difference is $2\|g\|^2/N$. Pairs meeting one another contribute at most $4t^2\|g\|^2/((n-1)N)$ to this expectation, using $(u-v)^2\le2u^2+2v^2$ and the uniform bound $t^2/(n-1)$ on the probability of meeting a fixed vertex. Conditioning on disjointness therefore gives at least $\|g\|^2/N$, proving (10.3).

Expose $a$ distinct blocks in uniform order without replacement. Let $H$ be the space of mean-zero functions constant on each block already exposed. The next block cuts its dimension by the rank of $L_E|_H$, at least $\sum_i\|L_Eg_i\|^2$ for any orthonormal basis of $H$ because the singular values are at most one. Every previously exposed block gives zero on $H$. Thus sampling from the remaining blocks only increases the average bound (10.3) for this basis. The expected final dimension is at most
\[
N\left(1-\frac q{4N}\right)^a\le N\exp(-aq/(4N)).
\]
Disconnection would leave positive dimension, so this bounds its probability.

The number $m$ of selected blocks in this sample is binomial with mean $pD$. Except with probability at most $\exp(-pD/8)$ it is at least $pD/2$. Conditional on such $m$, order them uniformly. After dropping any prescribed $J$ indices the remaining list is still uniform without replacement and has length at least $pD/4$ because $N\ge q$ and $\lambda/8\ge J$. Thus the failure probability for any deletion, summed over all $e$, is at most
\[
n\exp(-pD/8)+n^{1+dJ+t}\exp(-\lambda/32).
\]
Here $D^J\le n^{dJ}$ bounds the number of index choices, and $pDq/N=pR\ge\lambda/2$. Robust connectivity implies coverage since $N>1$. Removing the unsafe blocks now gives condition 3.

All stated failure probabilities sum to less than one. For explicit margins, $1+dJ+t\le 800t^2$ and $\lambda\ge 10^5 t^2\ln n$ under $n\ge(256t)^8$, by monotonicity of $n^{3/8}/\ln n$ and evaluation at the endpoint. Also $pD\ge\lambda/2$ and $2^M n^{-M/8}\le n^{-M/10}$ since $n\ge 2^{72}$. Each displayed union bound is then less than $1/10$. A single support satisfies all three conditions, completing the proof. $\square$

\section[Arithmetic consequences]{Arithmetic consequences}

\subsection{One support over the integers}

Section 10 constructs a family with an arithmetic property stronger than simultaneous genericity. In this section we return to the notation $b_j$ of the introduction. Take $s=t+1$ and a block family satisfying the three conditions there. Let $S_{\mathbb Z}$ be the polynomial ring over $\mathbb Z$ and let $F_{\mathbb Z}$ have its indicated zero-one coefficients. Define $I_{\mathbb Z}$ by taking the contraction kernels over the integers in degrees up to $d$ and all higher degrees.

\begin{proposition}
For the block family, formation of $I_{\mathbb Z}$ and $I_{\mathbb Z}^2$ as graded submodules commutes with arbitrary change of coefficient ring. Both graded quotients are finite free over $\mathbb Z$. In degree $2s$ the second quotient has the explicit basis $V_e$ of Section 10.
\end{proposition}

\begin{proof}
The degree-$s$ pairing has a right inverse over the integers by the clean completions, one for each degree-$t$ monomial. In the other degrees, the rank after reduction to any field has already been computed. It follows that the image of every contraction matrix is a direct summand over $\mathbb Z$. Indeed a nonunit nonzero Smith invariant would lower the rank modulo any prime dividing it. Thus the kernels base change, as is also clear from diagonal forms with entries zero and one.

For the square, take in each degree the map from the direct sum of tensor products of complementary pieces of $I_{\mathbb Z}$ to the corresponding polynomial piece. Its image after reduction is the square in that degree, by the kernel assertion. The constant ranks give the same Smith argument. The square quotient vanishes above degree $2s$, because it is free there of rank zero. Finally the classes $V_e$ pair integrally with the translation functionals as an identity matrix. Their span is a direct summand of full rank in a free group, which gives the asserted basis.
\end{proof}

In particular one can work over a nonreduced coefficient ring without introducing any extra monomial classes in this construction. The conclusion would not follow just from exhibiting a different support for each residue characteristic. For the nine-variable array in Section 9.5 the same proof applies, with the classes $E_e$ in degree four. The rank and basis statements there are simultaneous for the same integer array.

\subsection{A field-size bound in the full range}

The generic argument does give some rational examples over finite fields without finding a common support. The following estimate depends only on the dimensions of the matrices. We include it to specify the quantifiers in the all-characteristic statement.

\begin{proposition}
Suppose $(n,d)$ is covered by Theorem~\ref{main}. Put $a=b_{s-1}$, $r=b_{2s}-n$, $v=b_{2s+1}$, and let
\[
D=a+2a(r+v)+n.
\]
Over a finite field of size $q>D$, at least a proportion $1-D/q$ of the coefficient vectors satisfy the theorem, including independence of translations. The same estimate with $q$ replaced by $|E|$ holds for independent coefficients drawn uniformly from a finite subset $E$ of any field.
\end{proposition}

\begin{proof}
Work in the given field with the universal vector of coefficients. Choose a nonzero polynomial $a$-rowed maximal minor of the middle map. For every nonpivot column, multiply its monomial by that minor and subtract the pivot correction using the adjugate matrix, as in Section 7. The resulting kernel columns are homogeneous polynomials of degree $a$ in the coefficient vector. They give a basis wherever the chosen minor is nonzero.

Products have coefficient degree $2a$. Linear multiples by the variables have the same coefficient degree. Thus a nonzero $r$-rowed product minor and a nonzero $v$-rowed multiple minor have degrees $2ar$ and $2av$. They exist because the corresponding rank conditions hold on a dense open over the algebraic closure, meeting the chart. In the same way take a nonzero $n$-rowed minor of the translation matrix, of degree $n$. The product of the four minors is nonzero over the original field, and has degree $D$.

For a nonzero polynomial of degree $D$ in $m$ variables, at most $D|E|^{m-1}$ vectors of $E^m$ can be zeros. To see this, expand in the last variable, of degree $j$ say. The leading coefficient has degree at most $D-j$ and the induction hypothesis bounds its zero set. For every other choice of the first $m-1$ variables there are at most $j$ roots. The univariate case starts the induction. Applying the estimate proves the claim.
\end{proof}

For example, in the quintic case in five variables, $a=15$, $r=205$ and $v=330$, giving $D=16070$. Over any prime field one can thus obtain an example over an extension of degree at most $\lceil\log_q(D+1)\rceil$ if $q$ is the size of the starting field. In small characteristic the estimate is coarse. In particular the integer certificate for the quintic proves a rank assertion in one weight over a prime field, whereas the intersection over all five shifts was taken over its algebraic closure.

\section[An application to tensors]{A tensor application of the cubic construction}

\subsection{Recovering an algebra from an invertible slice}

The relation between degeneration of algebras and minimal tensor border rank has been developed in \cite{BL,JLP}. For symmetric tensors and iterated multiplication see also \cite{FOS}. We record how the nine-variable calculation supplies a fixed negative example for a decision problem without an associativity promise. The distinction between ordinary and symmetric border rank matters for general tensors. Only symmetric border rank is used in this section, and a symmetric tensor means a multilinear form rather than its restriction to the diagonal.

Let $V$ be an $m$-dimensional space, $T$ a symmetric trilinear form and $e\in V$ such that $B=T(e,-,-)$ is nondegenerate. Symmetric border rank at most $r$ means membership in the Zariski closure of sums of $r$ tensors $\lambda^{\otimes3}$ for $\lambda\in V^*$. The invertible slice implies a lower bound $m$, since the rank of a slice of a sum of $r$ cubes is at most $r$, a closed determinantal condition.

Define a commutative multiplication by
\[
B(x*y,z)=T(x,y,z).
\]
It has unit $e$, since the right hand side with $x=e$ is $B(y,z)$. A commutative associative unital law is called smoothable if it is in the closure of the laws isomorphic to the split product $k^m$. We keep track of a unit vector as part of a law. This is equivalent locally to recovering the unit when it is unique by a full-column-rank linear system. A Frobenius functional on such a law is a linear functional $\phi$ for which $\phi(x*y)$ is a perfect pairing.

\begin{proposition}
The symmetric border rank of $T$ equals $m$ if and only if the recovered law is associative and smoothable. If it is associative, $\phi=B(e,-)$ is a Frobenius functional and $T(x,y,z)=\phi((x*y)*z)$.
\end{proposition}

\begin{proof}
First suppose that $T=\sum_{i=1}^m\lambda_i^{\otimes3}$. Invertibility of $B$ forces the $\lambda_i$ to be a basis and all $\lambda_i(e)$ to be nonzero. Testing the recovered law against the dual coordinate vectors gives
\[
\lambda_i(x*y)=\frac{\lambda_i(x)\lambda_i(y)}{\lambda_i(e)} .
\]
Thus $\lambda_i/\lambda_i(e)$ are split algebra coordinates. The recovery map is regular on the open set $\det B\ne0$, by the formula for the inverse matrix. Intersecting the closure of sums with this open is the same as taking the relative closure there of the sums lying in it. The recovered law of a minimal-border-rank tensor therefore belongs to the closure of split laws. Associativity follows as it is a polynomial identity.

For the converse, $\phi(x*y)=B(x*y,e)=T(x,y,e)=B(x,y)$ and hence $\phi((x*y)*z)=T(x,y,z)$. Hold $\phi$ fixed on the vector space while varying the law. The map sending a law to $\phi((x*y)*z)$ is polynomial in the structure constants. For split laws its output is a sum of at most $m$ cubes in idempotent coordinates, since each scalar coefficient has a cube root in the algebraically closed field. Continuity and the invertible slice lower bound finish the proof.
\end{proof}

\subsection{A fixed algebra in length twenty}

Let $F$ be the row-and-column array of Section 9.5. As a vector space put
\[
A=k\oplus U\oplus U^*\oplus k\omega,\qquad \dim U=9.
\]
Give the first summand the unit, set $uv=F(u,v,-)$ for $u,v\in U$, set $u\eta=\eta(u)\omega$ for $\eta\in U^*$ and put all other products of positive degrees equal to zero. Associativity on three degree-one vectors follows from the symmetry of $F$, and in higher total degrees both bracketings vanish. The coefficient of $\omega$ gives a perfect multiplication pairing. By concision the algebra is generated by $U$ and the pairing description identifies it with the apolar algebra. Every table entry is zero or one.

This algebra is nonsmoothable as an abstract law. Indeed Proposition~\ref{family} excludes embedded smoothing, since the rank tests of Section 9.5 hold at this particular array. To see why this suffices, choose a monomial basis in the generators from $U$, including the unit. On the space of laws with specified unit on the underlying vector space, keep the nine generating vectors fixed. Evaluation of each basis monomial in these vectors is polynomial in the law and unit. Invert the determinant of their coordinate array. On this neighborhood the evaluations remain a basis, so the polynomial ring on the nine generators maps surjectively to a free family of quotients. The resulting morphism to the Hilbert scheme sends split laws to reduced schemes. An abstract smoothing would place the original point in the closure of the reduced locus, a contradiction.

It follows that the two decisions below are equivalent under polynomially many field operations and equality tests.
\begin{enumerate}
\item Decide whether a symmetric trilinear form with a specified invertible slice has symmetric border rank equal to the dimension.
\item Decide whether a commutative associative unital law with a specified Frobenius functional is smoothable.
\end{enumerate}
In the first direction recover the multiplication and test associativity on basis triples. If it fails, output the fixed length-twenty instance. Otherwise output the recovered law and functional. In the reverse direction form the symmetric tensor of the triple product and use the unit as the specified slice. Matrix inversion and tensor contractions require polynomially many operations. All recipes also have rational coefficients for rational input with the decisions taken over the algebraic closure. This equivalence alone gives no complexity lower bound for smoothability.

\section[Remaining range]{Remaining range and limitations}

The four-variable arguments leave the interval $15\le s<10^{10}-2$. Two aspects of the argument explain the size of the gap. First the sparse pattern is required to isolate every value with a separate pair of fresh labels. For small $m$ an isolated equation per unknown is much stronger than injectivity of the whole matrix. Second the candidate checks use a uniform estimate over all ordered triples. Even optimizing the constants in those estimates would leave a large finite search.

For a fixed four-variable degree the actual matrix needed by the perturbation argument is smaller than the matrix of all products in $S_{2s}$. There are $\binom m3$ values and $3\binom m3$ derivative coordinates. Removing the $m$ row constants leaves $4\binom m3-m$ unknowns. The four-set comparisons give at most $2\binom m4$ equations. At the conjectured endpoint $s=8$, $m=10$, these counts are $470$ and $420$. Thus those comparisons alone cannot prove the rank lemma at the endpoint. The full product count in Section 2 did allow the conclusion there. This difference identifies a loss specific to the restriction to multiset relations. Relations obtained by multiplying linear dependencies among the hyperplanes can supply further equations, and the rank lemma used here does not exploit them until after it has eliminated the value variables.

A separate issue is how the conclusions behave away from compressed top degree. The dimension argument uses the full row rank of the mixed block in the inverse-system pairing. This produces a flat family through the chosen point and allows a direct dimension comparison. For a general nonhomogeneous dual generator with noncompressed top form the lower terms can change the length. In particular the examples here do not compare smoothability with that of the first symmetric quotient in the general setting of \cite{IM}. Wu \cite{Wu} gives nonsmoothable examples having a smoothable first symmetric quotient. The compressed hypothesis puts the present calculation in a different part of the deformation problem.

\end{document}